\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc}
\definecolor{hvt}{HTML}{EC8000}\definecolor{hvtline}{HTML}{C96A00}\definecolor{hvtdark}{HTML}{8F4D00}\definecolor{hvtpale}{HTML}{FBE3C7}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{longtable}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\Nn}{\mathcal{N}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb{F}}
\title{Detecting and recovering a planted clique from copies of a phase state}
\author{Omar Shehab\\[2pt]
{\small Hudson Valley Theorists}\\
{\small\texttt{shehab@hvts.ai}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
\hyphenpenalty=10000 \exhyphenpenalty=10000 \sloppy
We study copies of a phase state on $\log_2\binom n2$ qubits whose amplitude signs encode the
edges of a graph with a clique planted on exactly $k$ vertices, the input of Havl\'i\v{c}ek,
Docter and Khot. For $k=n^{1/2-\eps}$ with fixed $0<\eps<\tfrac12$, the regime studied
throughout, order $n^2/k$ copies are necessary and sufficient for detection with unbounded
computation; the upper bound is a measurement that projects each candidate's
pairs onto the typical part of the planted state and combines the candidates by a threshold
projector, and its exponent is the entropy of the per-pair copy density. The two bounds meet
where this entropy equals the logarithm of the number of candidates, up to a constant in the
lower bound that is below one for every $\eps$ and tends to one as $\eps\to\tfrac12$; that this
point is the exact threshold is conjectured. For
polynomial-time tests on polynomially many copies, search hardness rules out any
non-vanishing advantage. For recovery of the planted set, Holevo's bound, a pairwise fidelity
bound and a star-window measurement locate the threshold between $M/k$ and $(1+\delta)M\ln
k/k$ copies, $M=\binom n2$; recovery of all but $o(k)$ vertices needs $\omega(M/k)$ copies and
reduces to finding a small seed of planted vertices, and the coupon-collector heuristic for
the upper bound is shown to have no quantum counterpart. A diagram collects the known results,
the new ones and the conjectures.
\end{abstract}

\section{Introduction}

\subsection{The problem}

A clique is \emph{planted} in a random graph when a set of vertices is chosen and every pair
inside it is made an edge, the other pairs being left to chance. The question is whether the
result can be told apart from a random graph without a planted set, and, if so, by what
means and at what cost. Throughout, the random graph is $G(n,1/2)$, in which each of the
$M=\binom n2$ pairs is an edge independently with probability $1/2$, and the planted set has
exactly $k$ vertices, chosen uniformly; we write $\Nn$ for the first law and $\D_k$ for the
second, and $m=\binom k2$ for the number of planted pairs.

Two tasks are distinguished. \emph{Search} asks for the planted set. \emph{Detection} asks for
one bit: planted or not. A detection procedure is a \emph{test}, and its \emph{advantage} is the
difference between its probabilities of answering ``planted'' under the two laws. Detection
with error tending to zero needs advantage tending to one; the weaker question, whether
\emph{any} non-vanishing advantage is possible, is the one that has turned out to be
delicate, and it is the question of this paper. A test may be limited in computation
(polynomial time) or not (the information-theoretic question); the two questions have
different answers, and the gap between them is the subject.

Quantum computation enters in two ways. A quantum algorithm may be given the graph as
classical data, in which case the question is whether quantum polynomial time can do what
classical polynomial time conjecturally cannot. Or the graph may be given as a quantum
state: as one coherent superposition over all graphs weighted by the square roots of their
probabilities, or as some number of copies of a state on $\log_2M$ qubits whose amplitude
signs are the edge indicators (a \emph{phase state}). In the second encoding the question
becomes how many copies are needed, and it is information-theoretic again. The quantum forms
of the question entered the planted clique literature in 2026: the quantum conjecture for a
classical graph in \cite{SSW26}, and the two quantum encodings in \cite{HDK26}.

For a graph given as classical data, the optimal advantage of polynomial-time tests at a fixed size is determined in the companion paper~\cite{PI}. Under the hardness of finding cliques of every size $o(\sqrt N)$, planted clique has also been reduced to tensor PCA of every order~\cite{CTP} and shown to imply key agreement~\cite{CKA}. This paper is about the phase-state input.

\subsection{What this paper adds}

\emph{Detection with unbounded computation} (Section~\ref{sec:copies}). Write $M=\binom n2$ and
$k=\lfloor n^{1/2-\eps}\rfloor$. Theorem~\ref{thm:lower}: the advantage of every test tends to
zero with $M/(2e^2k)$ copies. Theorem~\ref{thm:entropy}: constant advantage is attained with
$10\kappa M/k$ copies, $\kappa=(\frac12+\eps)/(\frac12-\eps)$, by a measurement whose error
exponent is the entropy of the copy density on the clique. So the number of copies needed is
of order $n^{3/2+\eps}$; the bounds of \cite{HDK26} were $n^{1+2\eps}\ln^2n$ and $n^2$.
Theorem~\ref{thm:copies} is a simpler, explicit test with $O(M\ln(en/k)/k)$ copies.
Theorem~\ref{thm:lower2} improves the constant of the lower bound to $c^*(\eps)Mq^*$, where
$Mq^*$ is the point at which the entropy of the copies on the clique equals $\ln\binom nk$,
with $c^*(\eps)<1$ for every $\eps$ and $c^*(\eps)\to1$ as $\eps\to\tfrac12$; for instance
$c^*(0.45)>0.999$ (Table~\ref{tab:cstar}). Conjecture~\ref{conj}: $Mq^*$ is the exact threshold
for every $\eps$.

\emph{Detection in polynomial time.} Corollary~\ref{cor:gap}: for tests running in polynomial
time on polynomially many copies, the bound of Theorem~I.2.3 for a classical graph applies, so
there is a gap between statistics and computation.

\emph{Recovery of the planted set} (Section~\ref{sec:recovery}). Theorem~\ref{thm:recovery}, by
Holevo's bound: with $cMq^*$ copies every measurement outputs the set with probability at most
$c+o(1)$. Theorems~\ref{thm:exact-lower} and~\ref{thm:partial}: success $1-o(1)$, and even
recovery of all but $o(k)$ vertices, needs $kt/M\to\infty$, a factor $\omega(1)$ more copies
than detection. Theorem~\ref{thm:exact-upper}: $(1+\delta)M\ln k/k$ copies recover the set
exactly. Theorem~\ref{thm:seeded} reduces recovery of all but $o(k)$ vertices to finding a
small seed of planted vertices; a measurement for the seed is analysed, conditionally, in the
companion paper~\cite{PIII} (Theorem~III.12.1). Lemma~\ref{lem:common} shows that the
coupon-collector heuristic behind the bound $M\ln k/k$ has no quantum counterpart, and
Conjecture~\ref{conj:recovery} states where the recovery thresholds are expected.

Section~\ref{sec:recovery} depends on Section~\ref{sec:copies}. Section~\ref{sec:hull} places the results in the technique hull of~\cite{H}.

\emph{Earlier papers by the author.} The case study~\cite{H} and the obstruction paper~\cite{F} cited in Section~\ref{sec:hull} were posted on anonymath.ai without author names; they were submitted there by the author of the present paper and, like this paper, written with an AI system.

Numbered statements of the companion papers are cited with a roman prefix: a number such as I.2.3 is statement~2.3 of~\cite{PI}, and III refers likewise to~\cite{PIII}, numbered as in the version in preparation. Numbers with prefix I refer to version~1 of~\cite{PI}.

\subsection{The phase diagram}

Figure~\ref{fig:copies} collects what is known about copies of the phase state, at one fixed size
$k=n^{1/2-\eps}$, in the form of a phase diagram: the horizontal axis is the number of copies, and
the rows (a) to (d) are ordered in time, each recording what was known after one paper or one
argument, with the shaded cells the ones that moved. The rows ask for which numbers of copies
constant advantage, and then recovery of the planted set, is possible. The caption states
which row is conditional and where a conjecture stands. The corresponding diagrams for tests
that receive the graph are in~\cite{PI}.

\begin{figure}[t]
\centering
\scalebox{0.92}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=west] at (-0.1,-0.75) {\textbf{Quantum tests given copies of the phase state of the graph,} $k=n^{1/2-\varepsilon}$: how many copies?};
\node[anchor=west] at (-0.1,-1.3) {(a) As of \cite{HDK26}};
\draw (0,-2.2) rectangle (1.9,-1.6); \node at (0.95,-1.9) {impossible};
\draw[dashed] (1.9,-2.2) rectangle (10.9,-1.6); \node at (6.4,-1.9) {open};
\draw (10.9,-2.2) rectangle (13,-1.6); \node at (11.95,-1.9) {possible};
\node[anchor=west] at (-0.1,-2.7) {(b) With Theorems~\ref{thm:lower} and~\ref{thm:entropy}; the constant at the boundary is Conjecture~\ref{conj}};
\draw (0,-3.6) rectangle (1.9,-3.0); \node at (0.95,-3.3) {impossible};
\draw[fill=black!22] (1.9,-3.6) rectangle (6.4,-3.0); \node at (4.15,-3.3) {impossible};
\draw[fill=black!22] (6.4,-3.6) rectangle (10.9,-3.0); \node at (8.65,-3.3) {possible};
\draw (10.9,-3.6) rectangle (13,-3.0); \node at (11.95,-3.3) {possible};
\foreach \x/\l in {1.9/{n^{1+2\varepsilon}\ln^2 n}, 6.4/{n^{3/2+\varepsilon}}, 10.9/{n^{2}}}
  \draw (\x,-3.6)--(\x,-3.75) node[below] {$\l$};
\node[anchor=west] at (-0.1,-4.75) {(c) Polynomial-time quantum tests on these copies (Corollary~\ref{cor:gap})};
\draw[fill=black!22] (0,-5.65) rectangle (13,-5.05); \node at (6.5,-5.35) {no, for every polynomial number of copies, if quantum search is hard};
\node[anchor=west] at (-0.1,-6.05) {(d) Exact recovery of the planted set from these copies, unbounded computation (Theorems~\ref{thm:recovery} to~\ref{thm:exact-upper})};
\draw[fill=black!22] (0,-7.7) rectangle (6.9,-6.4); \node[align=center] at (3.45,-7.05) {\footnotesize impossible: success $\le c+o(1)$ at $cMq^*$;\\[-1pt]\footnotesize success $<1-\Omega(1)$ at any $O(M/k)$};
\draw[dashed] (6.9,-7.7) rectangle (9.8,-6.4); \node[align=center,inner sep=1pt,font=\tiny] at (8.35,-7.05) {{\footnotesize open}\\conditional: Thm~III.12.1\\conjectured: Conj.~\ref{conj:recovery}};
\draw[fill=black!22] (9.8,-7.7) rectangle (13,-6.4); \node at (11.4,-7.05) {possible};
\foreach \x/\l in {6.4/{Mq^*\approx n^{3/2+\varepsilon}}, 9.8/{M\ln k/k}}
  \draw (\x,-7.7)--(\x,-7.85) node[below] {$\l$};
\end{tikzpicture}}
\caption{\small Copies of the phase state, at one size $k=n^{1/2-\eps}$. The number of copies
runs from left to right. In rows (a) and (b), ``possible'' and ``impossible'' refer to constant
advantage with unbounded computation; row (c) is about polynomial-time tests and assumes
quantum search hardness; row (d) is about recovering the set rather than detecting it. Solid
cells are theorems; dashed cells are open. Boundaries are up to factors $n^{o(1)}$; in row (b)
the two theorems meet at $n^{3/2+\eps}$ up to a constant factor, and the exact constant is
Conjecture~\ref{conj}, not a result. The shaded cells are the steps after \cite{HDK26}, all
results of this paper: Theorems~\ref{thm:lower} (left) and~\ref{thm:entropy}
(right) in row (b), Corollary~\ref{cor:gap} in row (c), and in row (d) Theorems~\ref{thm:recovery}
(success at most $c+o(1)$ below $Mq^*$), \ref{thm:exact-lower} and~\ref{thm:partial} (at any
$O(M/k)$, a constant fraction of the vertices is missed) and~\ref{thm:exact-upper}
($(1+\delta)M\ln k/k$ copies suffice); the threshold between is open, and
Lemma~\ref{lem:common} says why the left boundary is not easily moved to $M\ln k/k$. The
annotation in the open cell is not a result: Theorem~III.12.1 recovers all but
$o(k)$ vertices (not the exact set) from $\lambda M\ln k/k$ copies for every $\lambda>\tfrac13$,
under hypotheses listed there, each a statement about the regime that is sketched but not
proved. The second annotation is Conjecture~\ref{conj:recovery}, also not a result: all but $o(k)$ vertices from $\omega(M/k)$ copies, and the exact-recovery threshold at $M r(n,k)/k$ with $\omega(1)\le r\le(1+o(1))\ln k$.}\label{fig:copies}
\end{figure}

\subsection{History of the diagram}\label{sec:history}

\paragraph{Rows (a) to (d): copies of a phase state.} Phase states and the question of how
many copies are needed are from \cite{HDK26}. Their lower bound uses a comparison with a
product-state model and a second moment; their upper bound measures the copies one at a
time by the pair-parity measurement of the Hidden Matching problem \cite{BYJK08,KR06} and
reconstructs the graph. The classical counterpart, in which an algorithm chooses which pairs
to query, has complexity about $n^2/k^2$ up to logarithmic factors \cite{RS20}. Row (b) is
Theorems~\ref{thm:lower} and~\ref{thm:entropy} of this paper, row (c) is
Corollary~\ref{cor:gap}, and row (d) is Theorems~\ref{thm:recovery}, \ref{thm:exact-lower}
and~\ref{thm:exact-upper}: recovery of the set from copies, by Holevo's inequality, a
pairwise fidelity bound, and a measurement with a window on every star of the candidate. A
coupon-collector heuristic suggests $M\ln k/k$ as the recovery threshold;
Lemma~\ref{lem:common} shows that the heuristic has no quantum counterpart, so the cell between
the bounds is marked open, and Conjecture~\ref{conj:recovery} is stated for the all-but-$o(k)$
threshold only. Theorem~\ref{thm:copies} leaves a factor $\ln n$ between the two bounds of
row (b); Theorem~\ref{thm:entropy} removes it by replacing the per-pair Chernoff information by
the per-pair relative entropy, with a threshold projector over all candidates in place of a
union bound.

\section{Copies of a binary phase state}\label{sec:copies}

\subsection{Model and result}

Let $E$ be the set of pairs of vertices of $[n]$, $M=\binom n2$, and $m=\binom k2$. For a graph
$x\in\{0,1\}^E$ put $s_e(x)=2x_e-1$. Its \emph{binary phase state} \cite{HDK26} is
\[
|\psi_x\rangle=\frac1{\sqrt M}\sum_{e\in E}s_e(x)\,|e\rangle .
\]
Under the null law $P_0$ the graph is uniform. Under the planted law $P_1$ a uniformly random
set $C$ of $k$ vertices is chosen, $x_e=1$ for all pairs inside $C$, and the other coordinates
are uniform. A \emph{$t$-copy test} is a two-outcome measurement on $|\psi_x\rangle^{\otimes t}$
that does not depend on $x$; its advantage is the difference of its acceptance probabilities
under $x\sim P_1$ and $x\sim P_0$. No bound is placed on the complexity of the measurement.

For $k=\lfloor n^{1/2-\eps}\rfloor$ it is shown in \cite{HDK26} that constant advantage needs
$t=\Omega(n^{1+2\eps}\ln^2 n)$ (Proposition 2 there; in general
$\Omega\bigl(\tfrac Mm\ln^2\tfrac n{k^2}\bigr)$), and that $O(n^2)$ copies suffice, by separate
measurements of the copies (Proposition 3 there).

\begin{theorem}\label{thm:copies}
Let $3\le k\le n$ and put
\[
t_0=\Bigl\lceil \frac{16M}{m}\Bigl(k\ln\frac{en}{k}+18\Bigr)\Bigr\rceil .
\]
If $t_0\le M/4$, there is a $t_0$-copy test with advantage at least $1/1376$.
\end{theorem}

Since $M/m=n(n-1)/(k(k-1))$, the theorem gives $t_0=O\bigl(n^2\ln(en/k)/k\bigr)$, and the
condition $t_0\le M/4$ holds when $k\ge c\ln n$ for a suitable constant $c$. For
$k=\lfloor n^{1/2-\eps}\rfloor$ this is $O(n^{3/2+\eps}\ln n)$.

Let $D^{(t)}$ be the trace distance between the two $t$-copy ensembles
$\E_{x\sim P_b}\bigl[(|\psi_x\rangle\langle\psi_x|)^{\otimes t}\bigr]$, $b=0,1$; every $t$-copy test
has advantage at most $D^{(t)}$.

\begin{theorem}\label{thm:lower}
Let $0<\eps<1/2$, $\kappa=(\tfrac12+\eps)/(\tfrac12-\eps)$ and $\lambda=\min\{(1+\kappa)/2,\,2\}$.
Let $4\le k\le n^{1/2-\eps}$ and $t\le M/(2e^2k)$. Then
\[
D^{(t)}\;\le\;2\sqrt{\eta}+\sqrt{75\,b^2+2\eta},\qquad
\eta=k^{-(\lambda-1)}+2^{1-\sqrt k},\quad b=e^{1+2\lambda}\,\frac{k^{\lambda+1}}{n},
\]
provided $b\le1/4$. Since $b\le e^5n^{-\delta}$ with $\delta=1-(\tfrac12-\eps)(\lambda+1)>0$, the
right-hand side tends to zero when $k\to\infty$.
\end{theorem}

Theorem~\ref{thm:lower2} below improves the constant of Theorem~\ref{thm:lower}, to within
$10^{-3}$ of the conjectured sharp one when $\eps\ge0.45$. The third theorem removes the logarithm from
Theorem~\ref{thm:copies} by a different measurement. Let $\tilde q=\tfrac12\bigl(1-(1-2/M)^t\bigr)$, the probability that a given pair
occurs an odd number of times among $t$ uniform draws from $E$; with $q=t/M$ one has
$q(1-q)\le\tilde q\le q$.

\begin{theorem}\label{thm:entropy}
Let $3\le k\le n$, $1\le t\le M/3$, $q=t/M$, $0<\delta<1$, $0<\tau<1$ and
$i_0=\lceil(1-\delta)m\tilde q\rceil$. There is a $t$-copy test that accepts with probability at
most
\[
\frac2\tau\binom nk\Bigl(\frac q{1-q}\Bigr)^{i_0}
\]
under $P_0$, and with probability at least $\bigl(1-\frac1{\delta^2m\tilde q}-\sqrt\tau\bigr)^2$
under $P_1$ whenever the bracket is nonnegative.
\end{theorem}

The exponent $i_0\ln((1-q)/q)\approx(1-\delta)\,mq\ln(1/q)\approx(1-\delta)\,mH(q)$ is, up to
the factor $1-\delta$, the relative entropy between the copies restricted to the pairs of one
candidate clique and their null counterpart, which is the best possible error exponent for one
candidate by the quantum Stein lemma \cite{HP91,ON00}; the union over the $\binom nk$ candidates costs the
factor $\binom nk$. Theorem~\ref{thm:copies} extracts only $2q$ per pair, which is the Chernoff
information of the same pair, and this is where its logarithm comes from.

\begin{corollary}\label{cor:entropy}
Let $k=\lfloor n^{1/2-\eps}\rfloor$ with $0<\eps<\tfrac12$ fixed, and
$\kappa=(\tfrac12+\eps)/(\tfrac12-\eps)$. For all large $n$, a test on
$t=\lceil10\kappa M/k\rceil$ copies has advantage at least $1/8$. With Theorem~\ref{thm:lower},
the number of copies at which constant advantage becomes possible lies between $M/(2e^2k)$ and
$10\kappa M/k$, so it is of order $n^{3/2+\eps}$.
\end{corollary}

\begin{proof}
Take $\delta=\tfrac12$ and $\tau=\tfrac1{16}$ in Theorem~\ref{thm:entropy}. Put $q=t/M=c/k$ with
$c=10\kappa$ (rounding changes $c$ by $o(1)$). Since $k\ge3$, $m\ge k^2/3$; since $q\le\tfrac13$
for large $n$, $\tilde q\ge q(1-q)\ge2q/3$; so $m\tilde q\ge2ck/9\ge16$, the planted acceptance
is at least $(1-\tfrac14-\tfrac14)^2=\tfrac14$, and $i_0\ge m\tilde q/2\ge ck/9$. Also
$(1-q)/q\ge k/(2c)$. The null acceptance is at most
$32\binom nk(2c/k)^{ck/9}\le32\exp\bigl(k\ln(en/k)-\tfrac{ck}9\ln\tfrac k{2c}\bigr)$. As
$\ln(en/k)=(\tfrac12+\eps)\ln n+O(1)$ and $\ln(k/2c)=(\tfrac12-\eps)\ln n-O(1)$, the exponent
is $k\ln n\,(\tfrac12+\eps)(1-\tfrac{10}9)+O(k)\to-\infty$, so the null acceptance is below
$1/8$ for large $n$. The lower bound is Theorem~\ref{thm:lower} with $t=\lfloor M/(2e^2k)\rfloor$.
\end{proof}

The lower bound $\Omega(\tfrac Mm\ln^2\tfrac n{k^2})$ of \cite{HDK26} is the better one when $k$
is below about $\ln^2n$. Theorem~\ref{thm:copies} is kept because its measurement is explicit
and separate on the pairs; Theorem~\ref{thm:entropy} needs a projector that depends on all
$\binom nk$ candidates at once. Its proof is in Appendix~\ref{app:copies}.

\subsection{The compression isometry}\label{sec:comp}

For a string $\mathbf e=(e_1,\dots,e_t)\in E^t$ let $p(\mathbf e)\in\F_2^E$ be its parity vector:
the coordinate $e$ is $1$ when $e$ occurs an odd number of times. Let $w(z)=w_t(z)$ be the
probability that a uniform string has parity vector $z$. It depends only on the weight $|z|$.
By \cite[Eqs.~(9) and (11)]{HDK26} there is an isometry $V_t$, independent of $x$, with
\begin{equation}\label{eq:comp}
V_t\,|\psi_x\rangle^{\otimes t}=(-1)^t\sum_{z}\sqrt{w(z)}\,(-1)^{\langle x,z\rangle}\,|z\rangle ,
\end{equation}
a state of $M$ qubits. (Group the strings by parity vector; the amplitude of
$|\mathbf e\rangle$ is $M^{-t/2}\prod_j s_{e_j}(x)=M^{-t/2}(-1)^t(-1)^{\langle x,p(\mathbf e)\rangle}$.)

The proof of Theorem~\ref{thm:copies} uses only this isometry, a Hadamard measurement of the
compressed state and a fourth-moment bound; it is in Appendix~\ref{app:copies}. Figure~\ref{fig:pipeline} shows how the three measurements of this paper use the isometry.

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  bx/.style={draw,rounded corners=2pt,align=center,inner sep=4pt},
  outb/.style={draw,rounded corners=2pt,align=left,inner sep=4pt,text width=5.6cm,fill=black!6},
  ar/.style={-{Stealth[length=4pt]},semithick}]
\node[bx,text width=2.4cm] (in) at (0,0) {$t$ copies\\$|\psi_x\rangle^{\otimes t}$\\on $\log_2M$ qubits each};
\node[bx,text width=2.0cm,fill=hvtpale,draw=hvtline] (V) at (3.3,0) {isometry $V_t$\\Eq.~\eqref{eq:comp}\\(from \cite{HDK26})};
\node[bx,text width=3.6cm] (Z) at (7.0,0) {$\displaystyle\sum_z\sqrt{w(z)}\,(-1)^{\langle x,z\rangle}|z\rangle$\\on $M$ qubits; $z$ is the parity vector of $t$ uniform pairs};
\node[outb] (o1) at (13.3,2.9) {\textbf{Hadamard on every qubit}, read $y=x\oplus N$ (Lemma~\ref{lem:noise}); scan $\max_{C'}|T(C')|$ (Appendix~\ref{app:copies}).\\[1pt] Theorem~\ref{thm:copies}: $O(M\ln(en/k)/k)$ copies.};
\node[outb] (o2) at (13.3,0) {\textbf{Candidate windows} $i_0\le|z\cap E(C)|\le i_1$ (Lemmas~\ref{lem:ent-planted}, \ref{lem:ent-null}), combined by a threshold projector (Lemma~\ref{lem:threshold}).\\[1pt] Theorem~\ref{thm:entropy}: $10\kappa M/k$ copies.};
\node[outb] (o3) at (13.3,-2.9) {\textbf{Star windows}, at least $L$ ones on every star of a candidate, tried in turn (quantum union bound).\\[1pt] Theorem~\ref{thm:exact-upper}: exact recovery with $(1+\delta)M\ln k/k$ copies.};
\draw[ar] (in)--(V); \draw[ar] (V)--(Z);
\draw[ar] (Z.east)--++(0.35,0)|-(o1.west); \draw[ar] (Z.east)--(o2.west); \draw[ar] (Z.east)--++(0.35,0)|-(o3.west);
\end{tikzpicture}}
\caption{All the measurements of this paper start by applying the isometry $V_t$, which turns $t$
copies into one state on $M$ qubits indexed by parity vectors. The three measurements on that
state, and what each gives: the first two detect the planted set, the third recovers it.}\label{fig:pipeline}
\end{figure}

\subsection{Proof of Theorem~\ref{thm:lower}}

Figure~\ref{fig:roadmap} shows the steps of this proof and of the proof of Theorem~\ref{thm:lower2}.

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  bx/.style={draw,rounded corners=2pt,align=center,inner sep=3pt,text width=2.35cm,minimum height=1.3cm},
  rs/.style={bx,very thick,fill=black!8},
  ar/.style={-{Stealth[length=4pt]},semithick}]
\node[bx] (a) at (0,0) {$t$ copies};
\node[bx,fill=hvtpale,draw=hvtline] (b) at (2.9,0) {product model $\omega_0,\omega_1$\\Eq.~\eqref{eq:reduce}};
\node[bx] (c) at (5.8,0) {remove dense patterns\\Lemma~\ref{lem:eta}};
\node[bx] (d) at (8.7,0) {second moment against $\omega_0$\\Lemma~\ref{lem:G}};
\node[bx] (e) at (11.6,0) {sum over the overlap $R=|C\cap C'|$};
\node[rs] (f) at (14.5,0) {$t\le M/(2e^2k)$\\Theorem~\ref{thm:lower}};
\node[bx] (c2) at (5.8,-2.0) {Chernoff--KL caps (a), (b), (c)};
\node[bx] (e2) at (11.6,-2.0) {exponent negative at every overlap $x=\rho/k$};
\node[rs] (f2) at (14.5,-2.0) {$t\le c\,Mq^*$, $c<c^*(\eps)$\\Theorem~\ref{thm:lower2}};
\node[bx,dashed,text width=5.4cm] (g) at (10.15,-3.9) {Section~\ref{sec:limits}: no other truncation, prior or quantum $\chi^2$ divergence of this kind goes beyond $c^*(\eps)$ (a calculation)};
\draw[ar] (a)--(b) node[midway,above,font=\scriptsize] {$\le$};
\draw[ar] (b)--(c); \draw[ar] (c)--(d); \draw[ar] (d)--(e); \draw[ar] (e)--(f);
\draw[ar] (b.south)|-(c2.west); \draw[ar] (c2)--(d.south west); \draw[ar] (d.south)--(e2.north west); \draw[ar] (e2)--(f2);
\draw[ar,dashed] (g.north)--(e2.south);
\node[font=\scriptsize,text=black!65,align=center] at (5.8,0.95) {cost $2\sqrt{\eta}$ in trace norm};
\end{tikzpicture}}
\caption{The proofs of the two lower bounds. The copies are compared with a product model
(taken from \cite{HDK26}); the planted states are truncated by removing the patterns that are
dense on some vertex subset; the truncated states are compared with the null by a second
moment, summed over the overlap of two planted sets. The two theorems differ only in the
truncation.}\label{fig:roadmap}
\end{figure}

\subsubsection{Reduction to a product model}

Let $p=\tfrac12(1-e^{-4t/M})$, let $|\theta_\pm\rangle=\sqrt{1-p}\,|0\rangle\pm\sqrt p\,|1\rangle$,
and $|\varphi_x\rangle=\bigotimes_{e\in E}|\theta_{s_e(x)}\rangle$. Put
$\omega_b=\E_{x\sim P_b}|\varphi_x\rangle\langle\varphi_x|$. By \cite[proof of Lemma 9, Eq.~(19)]{HDK26},
\begin{equation}\label{eq:reduce}
D^{(t)}\le\|\omega_1-\omega_0\|_1 .
\end{equation}
(The families $|\varphi_x\rangle$ and $\sum_j\sqrt{e^{-2t}(2t)^j/j!}\,|j\rangle|\psi_x\rangle^{\otimes j}$
have the same Gram matrix, so one is mapped to the other by an isometry independent of $x$;
measuring $j$ yields at least $t$ copies with probability above $1/2$.) Here
$\omega_0=\sigma^{\otimes E}$ with $\sigma=\mathrm{diag}(1-p,p)$, and
\[
\omega_1=\E_C\bigl[\,|\Theta_C\rangle\langle\Theta_C|\otimes\sigma^{\otimes(E\setminus E(C))}\bigr],
\qquad |\Theta_C\rangle=|\theta_+\rangle^{\otimes E(C)}=\sum_{i\subseteq E(C)}a_i\,|i\rangle ,
\]
where $E(C)$ is the set of pairs inside $C$, a basis string is identified with the set $i$ of
its coordinates equal to $1$, and $a_i=\sqrt{\lambda_i}$ with
$\lambda_i=p^{|i|}(1-p)^{m-|i|}$. Write $\theta=pk$; since $p\le2t/M$, $\theta\le e^{-2}$.

\subsubsection{Truncation}

Under the weights $a_i^2$ the set $i$ is a random graph on $C$ in which each pair is present
independently with probability $p$. For $2\le\rho\le k$ let $L_\rho=\lfloor\lambda\rho\rfloor$.
Call $i\subseteq E(C)$ \emph{good} if every set $D\subseteq C$ of $\rho$ vertices, for every
$2\le\rho\le k$, contains at most $L_\rho$ pairs of $i$. Let
$|\widetilde\Theta_C\rangle=\sum_{i\ \mathrm{good}}a_i|i\rangle$ and let $\widetilde\omega_1$ be
defined as $\omega_1$ with $\widetilde\Theta_C$ in place of $\Theta_C$.

\begin{lemma}\label{lem:eta}
$\eta_0:=1-\|\widetilde\Theta_C\|^2\le k^{-(\lambda-1)}+2^{1-\sqrt k}=\eta$, and
$\|\omega_1-\widetilde\omega_1\|_1\le2\sqrt{\eta_0}$.
\end{lemma}

\begin{proof}
Fix $D$ with $\rho$ vertices; it has $r=\binom\rho2\le\rho^2/2$ pairs. With
$\ell=L_\rho+1>\lambda\rho$, the probability that $D$ contains at least $\ell$ pairs of $i$ is at
most $\binom r\ell p^\ell\le(erp/\ell)^\ell$, and $erp/\ell\le e\rho\theta/(2\lambda k)<1$, so this
is at most $(e\rho\theta/(2\lambda k))^{\lambda\rho}$. Multiplying by $\binom k\rho\le(ek/\rho)^\rho$,
\[
\eta_0\le\sum_{\rho=2}^k\Bigl[e\Bigl(\frac{e\theta}{2\lambda}\Bigr)^{\lambda}\Bigl(\frac\rho k\Bigr)^{\lambda-1}\Bigr]^\rho
\le\sum_{\rho=2}^k\Bigl[\frac12\Bigl(\frac\rho k\Bigr)^{\lambda-1}\Bigr]^\rho ,
\]
because $\theta\le e^{-2}$ and $\lambda\ge1$ give $e(e\theta/2\lambda)^\lambda\le e/(2e)$. For
$\rho\le\sqrt k$ the term is at most $2^{-\rho}k^{-(\lambda-1)}$; for $\rho>\sqrt k$ it is at most
$2^{-\rho}$. The second claim holds because
$\bigl\||u\rangle\langle u|-|v\rangle\langle v|\bigr\|_1\le(\|u\|+\|v\|)\|u-v\|$ and
$\|\Theta_C-\widetilde\Theta_C\|^2=\eta_0$.
\end{proof}

\subsubsection{Second moment of the truncated states}

For $r\ge0$ and $L\ge0$ let $F(r,L)=\sum_{w=0}^{\min(L,r)}\binom rw p^{w/2}(1-p)^{(r-w)/2}$.

\begin{lemma}\label{lem:G}
For sets $C,C'$ of $k$ vertices with $R=|C\cap C'|$ let
\[
G(C,C')=\mathrm{Tr}\bigl(\widetilde\rho_C\,\omega_0^{-1/2}\,\widetilde\rho_{C'}\,\omega_0^{-1/2}\bigr),
\qquad\widetilde\rho_C=|\widetilde\Theta_C\rangle\langle\widetilde\Theta_C|\otimes\sigma^{\otimes(E\setminus E(C))}.
\]
Then $G(C,C')\le1$ if $R\le1$ and $G(C,C')\le F\bigl(\tbinom R2,L_R\bigr)^2$ if $R\ge2$. Moreover
\[
\|\widetilde\omega_1-\omega_0\|_1^2\le\E_{C,C'}G(C,C')-1+2\eta_0 .
\]
\end{lemma}

\begin{proof}
Let $S=E(C\cap C')$, $A=E(C)\setminus S$, $B=E(C')\setminus S$. Since $a_j=\sqrt{\lambda_j}$,
\[
\omega_0^{-1/2}\widetilde\rho_{C'}\omega_0^{-1/2}=\sum_{j,j'\ \mathrm{good}}|j\rangle\langle j'|\otimes\mathbf 1_{E\setminus E(C')} .
\]
In the trace with $\widetilde\rho_C=\sum_{i,i'\ \mathrm{good}}a_ia_{i'}|i\rangle\langle i'|\otimes\sigma^{\otimes(E\setminus E(C))}$,
the coordinates in $B$ meet the diagonal $\sigma$, which forces $j_B=j'_B$ and gives the weight
$\lambda_{j_B}$; those in $A$ meet the identity, which forces $i_A=i'_A$; those in $S$ give
$i_S=j'_S=:u$ and $i'_S=j_S=:v$; the remaining coordinates contribute $\mathrm{Tr}\,\sigma=1$. Hence
\begin{align*}
G(C,C')=\sum_{i_A\subseteq A}\ \sum_{j_B\subseteq B}\lambda_{i_A}\lambda_{j_B}
\sum_{u,v\subseteq S}\sqrt{\lambda_u\lambda_v}\;&\mathbf 1\bigl[(i_A,u),(i_A,v)\ \text{good for }C\bigr]\\
{}\cdot{}&\mathbf 1\bigl[(j_B,u),(j_B,v)\ \text{good for }C'\bigr].
\end{align*}
All terms are nonnegative. If $R\ge2$, goodness for $C$ applied to $D=C\cap C'$ implies
$|u|,|v|\le L_R$; keeping only this condition gives
$G\le\bigl(\sum_{u\subseteq S,\,|u|\le L_R}\sqrt{\lambda_u}\bigr)^2=F(\tbinom R2,L_R)^2$, the sums over
$i_A$ and $j_B$ being at most $1$. If $R\le1$, $S$ is empty and $G\le1$.

For the last claim apply the inequality
$\|X\|_1^2\le\mathrm{Tr}(XW^{-1/2}XW^{-1/2})$, valid for a positive definite density matrix $W$
\cite[Lemma 8]{HDK26}, to $X=\widetilde\omega_1-\omega_0$ and $W=\omega_0$, and use
$\mathrm{Tr}\,\widetilde\omega_1=1-\eta_0$.
\end{proof}

\subsubsection{Summing over the overlap}

Let $\rho\ge2$, $r=\binom\rho2$, $L=L_\rho$ and $x=r\sqrt p\le\rho^2\sqrt\theta/(2\sqrt k)$. Since
$\binom rwp^{w/2}\le x^w/w!$, and $x^w/w!$ is at most $e^x\le e^L$ if $x\le L$ and at most
$(ex/L)^L$ for $w\le L$ if $x>L$,
\[
F(r,L)\le(L+1)\bigl(e\max\{1,x/L\}\bigr)^L\le(2\rho+1)\bigl(e\max\{1,\rho\sqrt\theta/(2\sqrt k)\}\bigr)^{\lambda\rho},
\]
using $\rho\le L\le\lambda\rho\le2\rho$. As in \cite{HDK26}, $\Pr[R=\rho]\le a^\rho/\rho!\le(ea/\rho)^\rho$
with $a=k^2/n$. Therefore
\[
\Pr[R=\rho]\,F(r,L)^2\le(2\rho+1)^2\Bigl[\frac{ea}{\rho}\,e^{2\lambda}\max\Bigl\{1,\frac{\rho^2\theta}{4k}\Bigr\}^{\lambda}\Bigr]^\rho .
\]
If $\rho^2\theta\le4k$ the bracket is at most $e^{1+2\lambda}a/2\le b$. Otherwise it equals
$e^{1+2\lambda}a\,\rho^{2\lambda-1}(\theta/4k)^\lambda\le e^{1+2\lambda}(\theta/4)^\lambda k^{\lambda+1}/n\le b$,
because $\rho\le k$. With $b\le1/4$,
\[
\E_{C,C'}G-1\le\sum_{\rho\ge2}\Pr[R=\rho]\,F\bigl(\tbinom\rho2,L_\rho\bigr)^2\le\sum_{\rho\ge2}(2\rho+1)^2b^\rho\le75\,b^2 .
\]
By \eqref{eq:reduce} and Lemmas~\ref{lem:eta} and~\ref{lem:G},
$D^{(t)}\le\|\omega_1-\widetilde\omega_1\|_1+\|\widetilde\omega_1-\omega_0\|_1\le2\sqrt{\eta}+\sqrt{75b^2+2\eta}$.
Finally $k^{\lambda+1}\le n^{(1/2-\eps)(\lambda+1)}=n^{1-\delta}$, and $\delta>0$ because
$\lambda<\kappa$. \qed

\subsection{Proof of Theorem~\ref{thm:entropy}}

\subsubsection{The two ensembles after the isometry}

Apply the isometry $V_t$ of \eqref{eq:comp}; it does not depend on $x$, so a test may be
designed on its image. For $z\in\F_2^E$ write $w(z)=w_t(z)$ as before; it depends only on $|z|$,
and we write $w(j)$ for its value at weight $j$, so that $\sum_j\binom Mjw(j)=1$ and $w(j)=0$
for $j>t$. Averaging $(-1)^{\langle x,z\rangle+\langle x,z'\rangle}$ over $x$ gives, under
$P_0$,
\[
\omega_0=\sum_zw(z)\,|z\rangle\langle z| .
\]
Under $P_1$ with planted set $C$, $x_e=1$ on $E(C)$ and the other coordinates are uniform; for
$z=(z_{\mathrm r},u)$ with $z_{\mathrm r}\subseteq E\setminus E(C)$ and $u\subseteq E(C)$, the
average of the phase is $(-1)^{|u|+|u'|}$ if $z_{\mathrm r}=z'_{\mathrm r}$ and $0$ otherwise.
Hence
\[
\omega_{1,C}=\sum_{z_{\mathrm r}}|\Phi_{z_{\mathrm r}}\rangle\langle\Phi_{z_{\mathrm r}}|,\qquad
|\Phi_{z_{\mathrm r}}\rangle=\sum_{u\subseteq E(C)}\sqrt{w(z_{\mathrm r}\cup u)}\,(-1)^{|u|}\,|z_{\mathrm r},u\rangle ,
\]
a sum of orthogonal unnormalized vectors, one for each $z_{\mathrm r}$, and
$\omega_1=\E_C\,\omega_{1,C}$.

\subsubsection{The candidate projectors}

Let $U=\{u\subseteq E(C):i_0\le|u|\le i_1\}$ with $i_1=\lfloor(1+\delta)m\tilde q\rfloor$, let
$|\widetilde\Phi_{z_{\mathrm r}}\rangle$ be $|\Phi_{z_{\mathrm r}}\rangle$ with the sum restricted to
$u\in U$, and let $\Pi_C$ be the orthogonal projector onto the span of the
$|\widetilde\Phi_{z_{\mathrm r}}\rangle$, $z_{\mathrm r}\subseteq E\setminus E(C)$. These vectors
are orthogonal, so $\Pi_C=\sum_{z_{\mathrm r}}|\widetilde\Phi_{z_{\mathrm r}}\rangle\langle\widetilde\Phi_{z_{\mathrm r}}|/\|\widetilde\Phi_{z_{\mathrm r}}\|^2$
over the $z_{\mathrm r}$ with $\widetilde\Phi_{z_{\mathrm r}}\ne0$.

\begin{lemma}\label{lem:ent-planted}
$\mathrm{Tr}(\Pi_C\,\omega_{1,C})\ge1-1/(\delta^2m\tilde q)$.
\end{lemma}

\begin{proof}
Since $\langle\widetilde\Phi_{z_{\mathrm r}}|\Phi_{z_{\mathrm r}}\rangle=\|\widetilde\Phi_{z_{\mathrm r}}\|^2$,
the trace equals $\sum_{z_{\mathrm r}}\sum_{u\in U}w(z_{\mathrm r}\cup u)=\Pr[i_0\le X\le i_1]$,
where $X=|z\cap E(C)|$ for the parity vector $z$ of $t$ uniform draws. Each $z_e$ has mean
$\tilde q$, so $\E X=m\tilde q$; and for $e\ne e'$,
$\mathrm{Cov}(z_e,z_{e'})=\tfrac14\bigl[(1-4/M)^t-(1-2/M)^{2t}\bigr]\le0$ because
$1-4/M\le(1-2/M)^2$. Hence $\Var X\le m\tilde q$, and Chebyshev's inequality gives
$\Pr[|X-m\tilde q|>\delta m\tilde q]\le1/(\delta^2m\tilde q)$.
\end{proof}

\begin{lemma}\label{lem:ent-null}
$\mathrm{Tr}(\Pi_C\,\omega_0)\le2\,(q/(1-q))^{i_0}$.
\end{lemma}

\begin{proof}
As $\omega_0$ is diagonal, the block for $z_{\mathrm r}$ contributes
$\sum_{u\in U}w(z_{\mathrm r}\cup u)^2/\sum_{u\in U}w(z_{\mathrm r}\cup u)\le\max_{u\in U}w(z_{\mathrm r}\cup u)\le\sum_{i=i_0}^{i_1}w(|z_{\mathrm r}|+i)$.
Summing over the $\binom{M-m}j$ sets $z_{\mathrm r}$ of each weight $j$,
\[
\mathrm{Tr}(\Pi_C\omega_0)\le\sum_{i=i_0}^{i_1}\sum_j\binom{M-m}j\,w(j+i).
\]
Only $j+i\le t$ contributes. For such $j$,
$\binom{M-m}j\le\binom Mj\le\binom M{j+i}\bigl(\tfrac{j+i}{M-j-i+1}\bigr)^i\le\binom M{j+i}\bigl(\tfrac t{M-t}\bigr)^i$,
because $\binom M{j+i}/\binom Mj=\prod_{l=1}^i\frac{M-j-i+l}{j+l}$ and each factor is at least
$\frac{M-j-i+1}{j+i}$. Hence the inner sum is at most $(q/(1-q))^i\sum_{j'}\binom M{j'}w(j')=(q/(1-q))^i$,
and the geometric sum is at most $(q/(1-q))^{i_0}/(1-q/(1-q))\le2(q/(1-q))^{i_0}$ as $q\le\tfrac13$.
\end{proof}

\subsubsection{A threshold projector in place of a union bound}

\begin{lemma}\label{lem:threshold}
Let $\Pi_1,\dots,\Pi_N$ be orthogonal projectors, $A=\sum_j\Pi_j$, $0<\tau<1$, and let $P$ be the
spectral projector of $A$ for the eigenvalues in $[\tau,\infty)$. Then $P\le A/\tau$, and for
every density matrix $\omega$ and every $j$ with $\mathrm{Tr}(\Pi_j\omega)\ge\sqrt\tau$,
\[
\mathrm{Tr}(P\omega)\ge\bigl(\mathrm{Tr}(\Pi_j\omega)-\sqrt\tau\bigr)^2 .
\]
\end{lemma}

\begin{proof}
$A\ge\tau P$ by the spectral theorem. Let $P^\perp=1-P$; then $P^\perp AP^\perp\le\tau P^\perp$,
and $A\ge\Pi_j$, so for every vector $v$,
$\|\Pi_jP^\perp v\|^2\le\langle v|P^\perp AP^\perp|v\rangle\le\tau\|P^\perp v\|^2\le\tau\|v\|^2$.
Thus $\|Pv\|\ge\|\Pi_jPv\|\ge\|\Pi_jv\|-\|\Pi_jP^\perp v\|\ge\|\Pi_jv\|-\sqrt\tau\,\|v\|$. Write
$\omega=\sum_a|v_a\rangle\langle v_a|$ with $\sum_a\|v_a\|^2=1$. By the Cauchy--Schwarz
inequality and then the bound just proved,
\[
\mathrm{Tr}(P\omega)=\sum_a\|Pv_a\|^2\ge\Bigl(\sum_a\|Pv_a\|\,\|v_a\|\Bigr)^2
\ge\Bigl(\sum_a\|\Pi_jv_a\|\,\|v_a\|-\sqrt\tau\Bigr)^2
\ge\bigl(\mathrm{Tr}(\Pi_j\omega)-\sqrt\tau\bigr)^2,
\]
where the last step uses $\|\Pi_jv_a\|\,\|v_a\|\ge\|\Pi_jv_a\|^2$ and
$\sum_a\|\Pi_jv_a\|^2=\mathrm{Tr}(\Pi_j\omega)\ge\sqrt\tau$. (Squaring is allowed because the
bracket before the last step is at least the last bracket, which is nonnegative.)
\end{proof}

\subsubsection{Conclusion}

The test applies $V_t$ and then the two-outcome measurement $\{P,1-P\}$ with $P$ the
spectral projector of $A=\sum_C\Pi_C$ for $[\tau,\infty)$, the sum over all $\binom nk$ sets
$C$. Under $P_0$, by Lemma~\ref{lem:threshold} and Lemma~\ref{lem:ent-null} and the symmetry
between the $C$,
$\mathrm{Tr}(P\omega_0)\le\mathrm{Tr}(A\omega_0)/\tau=\binom nk\mathrm{Tr}(\Pi_C\omega_0)/\tau\le\frac2\tau\binom nk(q/(1-q))^{i_0}$.
Under $P_1$ with planted set $C$, Lemma~\ref{lem:threshold} with $j=C$ and
Lemma~\ref{lem:ent-planted} give
$\mathrm{Tr}(P\omega_{1,C})\ge(1-1/(\delta^2m\tilde q)-\sqrt\tau)^2$; average over $C$. \qed

\begin{remark}[Checks]
The formulas for $\omega_0$ and $\omega_{1,C}$, the identity
$\mathrm{Tr}(\Pi_C\omega_{1,C})=\Pr[i_0\le X\le i_1]$, Lemma~\ref{lem:ent-null} and both parts of
Lemma~\ref{lem:threshold} were compared with a direct computation on the $2^{10}$-dimensional
space for $n=5$, $k\in\{3,4\}$, $t\in\{3,4\}$, with $w$ obtained by enumerating all $M^t$ strings;
all identities hold to machine precision and all inequalities hold. For
$n=10^8$, $k=\lfloor n^{0.4}\rfloor=1584$ the smallest $t$ allowed by Theorem~\ref{thm:entropy}
with $\delta=\tfrac12$, $\tau=\tfrac1{16}$ and advantage $1/8$ is $3.0\cdot10^{13}$, against
$1.2\cdot10^{15}$ from Theorem~\ref{thm:copies} and $2.1\cdot10^{11}$ from
Theorem~\ref{thm:lower}; for $n=10^{16}$ the three numbers are $1.4\cdot10^{26}$,
$1.5\cdot10^{28}$ and $1.3\cdot10^{24}$. The ratio to Theorem~\ref{thm:copies} grows like
$\ln k$, the ratio to the lower bound stays near $100$.
\end{remark}

\subsection{An improved constant in the lower bound}\label{sec:lower2}

Let $q^*=q^*(n,k)$ be defined by $mH(q^*)=\ln\binom nk$, where $H$ is the binary entropy
in natural units; for $k=\lfloor n^{1/2-\eps}\rfloor$ one has $q^*k\to2\kappa$ with
$\kappa=(\tfrac12+\eps)/(\tfrac12-\eps)$. Theorem~\ref{thm:lower} says that the advantage
vanishes with $t\le M/(2e^2k)\approx Mq^*/(4e^2\kappa)$ copies, and Theorem~\ref{thm:entropy}
that it is constant with $(1+o(1))Mq^*$ copies. The following theorem replaces $1/(4e^2\kappa)$ by
a constant $c^*(\eps)<1$ that tends to $1$ as $\eps\to\tfrac12$.

Let $\varphi(g)=(1+g)\ln(1+g)-g$ for $g\ge0$, an increasing bijection of $[0,\infty)$. For
$0<c\le1$ and $0<x<1$ put
\[
g_c(x)=\min\Bigl\{\varphi^{-1}\Bigl(\frac{H(x)}{\kappa c\,x^2}\Bigr),\
\frac1{x^2}\sqrt{\frac{2(1-x^2)H(x)}{\kappa c}}\Bigr\},\qquad g_c(1)=0,
\]
and let $c^*(\eps)$ be the supremum of the $c\in(0,1]$ with $c\,x\,(1+g_c(x))<1$ for all
$x\in(0,1]$. Since $x(1+g_c(x))\to1/(\kappa c)$ as $x\to0$ and $\kappa>1$, the condition
holds near $0$; at $x=1$ it reads $c<1$. Near $x=1$ the condition is slightly stronger: with
$u=1-x$, the second term in $g_c$ is $2u\sqrt{\ln(1/u)/(\kappa c)}\,(1+o(1))$ and is the
smaller one, so $x(1+g_c(x))=1+u\bigl(2\sqrt{\ln(1/u)/(\kappa c)}-1\bigr)+o(u)$, which exceeds
$1$ once $\ln(1/u)>\kappa c/4$. Hence $c^*(\eps)<1$ for every $\eps<\tfrac12$; the gap $1-c^*(\eps)$
is about $2\cdot10^{-5}$ at $\eps=0.47$ and tends to zero as $\eps\to\tfrac12$
(Table~\ref{tab:cstar}). Whether the sharp constant $1$ holds for any $\eps$ is open.

\begin{theorem}\label{thm:lower2}
Let $0<\eps<\tfrac12$, $k=\lfloor n^{1/2-\eps}\rfloor$ and $0<c<c^*(\eps)$. If
$t\le c\,Mq^*$, then $D^{(t)}\to0$ as $n\to\infty$.
\end{theorem}

\begin{table}[t]
\centering\small
\begin{tabular}{ccccc}
\toprule
$\eps$ & $\kappa$ & $c^*$ without (c) & $c^*(\eps)$ & Theorem~\ref{thm:lower}: $1/(4e^2\kappa)$\\
\midrule
0.01 & 1.04 & 0.163 & 0.163 & 0.0325 \\
0.02 & 1.08 & 0.186 & 0.186 & 0.0312 \\
0.05 & 1.22 & 0.249 & 0.249 & 0.0277 \\
0.10 & 1.50 & 0.344 & 0.344 & 0.0226 \\
0.20 & 2.33 & 0.516 & 0.516 & 0.0145 \\
0.30 & 4.00 & 0.674 & 0.691 & 0.0085 \\
0.40 & 9.00 & 0.825 & 0.905 & 0.0038 \\
0.45 & 19.0 & 0.903 & 0.9991 & 0.0018 \\
0.47 & 32.3 & 0.93 & 0.99998 & 0.0012 \\
\bottomrule
\end{tabular}
\caption{The constant of Theorem~\ref{thm:lower2}: with $t\le cMq^*$ copies the advantage
vanishes for every $c<c^*(\eps)$, while $(1+o(1))Mq^*$ copies suffice. The third column
uses only the truncation family (b) of the proof; the last column is the constant of
Theorem~\ref{thm:lower} in the same normalization. The column $c^*(\eps)$ is computed from the
definition, maximizing over a grid of $x$ that is refined geometrically towards $x=1$. For
$\eps\ge0.45$ the binding overlap is close to $x=1$ ($1-x\approx10^{-2}$ at $\eps=0.45$ and
$3\cdot10^{-4}$ at $\eps=0.47$), and $c^*(\eps)$ is close to but below $1$. Figure~\ref{fig:cstar}
plots the same values.}\label{tab:cstar}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[black!7] (0.2,5.0) rectangle (10,5.9);
\fill[hvtpale] (0.200,0) -- (0.200,0.815) -- (0.400,0.930) -- (1.000,1.245) -- (2.000,1.720) -- (4.000,2.580) -- (6.000,3.455) -- (8.000,4.525) -- (9.000,4.995) -- (9.400,4.9999) -- (9.400,0) -- cycle;
\draw[->] (0,0)--(10.4,0) node[right] {$\eps$};
\draw[->] (0,0)--(0,6.2) node[above] {copies$/Mq^*$};
\foreach \e in {0,0.1,0.2,0.3,0.4,0.5} {\draw (20*\e,0)--(20*\e,-0.1) node[below] {$\e$};}
\foreach \v in {0,0.25,0.5,0.75,1} {\draw (0,5*\v)--(-0.1,5*\v) node[left] {$\v$};}
\draw[dashed,thick] (0.2,5)--(10,5);
\draw[hvtline,very thick] (0.200,0.815) -- (0.400,0.930) -- (1.000,1.245) -- (2.000,1.720) -- (4.000,2.580) -- (6.000,3.455) -- (8.000,4.525) -- (9.000,4.995) -- (9.400,4.9999);
\node[anchor=west,font=\scriptsize,text=hvtdark,align=left] at (0.4,4.45) {$c^*(\eps)<1$ for every $\eps$;\\$1-c^*\approx2\cdot10^{-5}$ at $\eps=0.47$};
\draw[hvtline,densely dashed,thick] (0.200,0.815) -- (0.400,0.930) -- (1.000,1.245) -- (2.000,1.720) -- (4.000,2.580) -- (6.000,3.370) -- (8.000,4.125) -- (9.000,4.515) -- (9.400,4.650);
\draw[black!70,thick] (0.200,0.163) -- (0.400,0.156) -- (0.600,0.150) -- (0.800,0.144) -- (1.000,0.138) -- (1.200,0.133) -- (1.400,0.128) -- (1.600,0.123) -- (1.800,0.118) -- (2.000,0.113) -- (2.200,0.108) -- (2.400,0.104) -- (2.600,0.099) -- (2.800,0.095) -- (3.000,0.091) -- (3.200,0.087) -- (3.400,0.083) -- (3.600,0.080) -- (3.800,0.076) -- (4.000,0.073) -- (4.200,0.069) -- (4.400,0.066) -- (4.600,0.063) -- (4.800,0.059) -- (5.000,0.056) -- (5.200,0.053) -- (5.400,0.051) -- (5.600,0.048) -- (5.800,0.045) -- (6.000,0.042) -- (6.200,0.040) -- (6.400,0.037) -- (6.600,0.035) -- (6.800,0.032) -- (7.000,0.030) -- (7.200,0.028) -- (7.400,0.025) -- (7.600,0.023) -- (7.800,0.021) -- (8.000,0.019) -- (8.200,0.017) -- (8.400,0.015) -- (8.600,0.013) -- (8.800,0.011) -- (9.000,0.009) -- (9.200,0.007) -- (9.400,0.005) -- (9.600,0.003) -- (9.800,0.002);
\node[anchor=west,font=\footnotesize] at (0.4,5.45) {constant advantage possible with $(1+o(1))Mq^*$ copies (Theorem~\ref{thm:entropy})};
\node[anchor=west,font=\footnotesize,align=left] at (0.5,3.55) {open: Conjecture~\ref{conj}\\says advantage $o(1)$ up to $1$};
\node[anchor=west,font=\footnotesize,align=left,text=hvtdark] at (5.6,1.6) {advantage $\to0$ below $c^*(\eps)$\\(Theorem~\ref{thm:lower2})};
\node[anchor=west,font=\scriptsize,text=hvtdark] at (7.0,2.95) {without family (c)};
\draw[hvtline] (8.0,3.15)--(8.0,4.0);
\node[anchor=west,font=\scriptsize,text=black!70] at (5.6,0.42) {Theorem~\ref{thm:lower}: $1/(4e^2\kappa)$};
\end{tikzpicture}
\caption{The constants of Table~\ref{tab:cstar} against $\eps$, for $k=n^{1/2-\eps}$, in units of
$Mq^*$. Below the solid orange curve $c^*(\eps)$ the advantage of every test tends to zero
(Theorem~\ref{thm:lower2}); the dashed orange curve is the same bound with truncation family (b)
alone, and the grey curve is the constant of Theorem~\ref{thm:lower}. At $1$ (dashed line)
constant advantage becomes possible. The white band between $c^*(\eps)$ and $1$ is open; it
narrows to about $10^{-3}$ at $\eps=0.45$ and $2\cdot10^{-5}$ at $\eps=0.47$, too thin to see,
but it does not close: $c^*(\eps)<1$ for every $\eps$. The curves join the tabulated values by straight segments and stop at the last tabulated value, $\eps=0.47$.}\label{fig:cstar}
\end{figure}

\begin{proof}
Fix $c<c_1<c^*(\eps)$. \emph{Reduction.} In place of \eqref{eq:reduce} use the product
state with Poisson parameter $\lambda=(1+\delta)t$, $\delta=(c_1-c)/c$: it yields at least $t$
copies with probability $1-o(1)$, so $D^{(t)}\le\|\omega_1-\omega_0\|_1+o(1)$ for the product
model with $p=\tfrac12(1-e^{-2\lambda/M})\le\lambda/M\le c_1q^*$. Write $\theta=pk\le2\kappa c_1(1+o(1))$.

\emph{Truncation.} Let $w_n\to\infty$ with $w_n=o(\ln n)$, $\delta'=(mp)^{-1/3}$, and for
$2\le\rho\le k$ let $\nu_\rho=\ln\binom k\rho+2\ln(\rho+1)+w_n$. Call $i\subseteq E(C)$ good if
\begin{enumerate}
\item[(a)] $|i|\le(1+\delta')mp$;
\item[(b)] for every $D\subseteq C$ with $|D|=\rho\ge2$, $|i\cap E(D)|\le L^{\mathrm d}_\rho$, the
least integer $L$ with $r\,\mathrm{KL}(L/r\,\|\,p)\ge\nu_\rho$, $r=\binom\rho2$, where
$\mathrm{KL}(x\|p)=x\ln\frac xp+(1-x)\ln\frac{1-x}{1-p}$;
\item[(c)] for every $T\subseteq C$ with $|T|=s$, $1\le s\le k-2$, the number of pairs of $i$
that meet $T$ is at least $N_sp-y_s$, where $N_s=sk-\binom{s+1}2$ is the number of pairs of
$C$ meeting $T$ and $y_s=\sqrt{2N_sp\,\nu_{k-s}}$.
\end{enumerate}
By the Chernoff bounds $\Pr[\Bin(r,p)\ge L]\le e^{-r\mathrm{KL}(L/r\|p)}$ and
$\Pr[\Bin(N,p)\le Np-y]\le e^{-y^2/(2Np)}$ and the union bound,
$\eta_0\le e^{-\delta'^2mp/3}+2e^{-w_n}\sum_{\rho\ge2}(\rho+1)^{-2}\to0$. A good $i$ satisfies,
for every $D$ with $|D|=\rho$ and $T=C\setminus D$,
$|i\cap E(D)|=|i|-|\{e\in i:e\cap T\ne\emptyset\}|\le rp+\delta'mp+y_{k-\rho}=:L^{\mathrm c}_\rho$;
so $|i\cap E(D)|\le L_\rho:=\min\{L^{\mathrm d}_\rho,L^{\mathrm c}_\rho\}$. Lemma~\ref{lem:eta}
holds with this $\eta_0$, and Lemma~\ref{lem:G} holds verbatim with $L_R$ in place of the
former $L_R$.

\emph{One overlap.} For $w\le L$ one has $\binom rwp^{w/2}\le(r\sqrt p)^w/w!$, so
$F(r,L)\le(L+1)\bigl(e\max\{1,r\sqrt p/L\}\bigr)^L$ as in the proof of
Theorem~\ref{thm:lower}, and $\Pr[R=\rho]\le(ea/\rho)^\rho$ with $a=k^2/n$. For
$\rho\le\sqrt k$ use instead $F(r,L)\le F(r,r)\le e^{r\sqrt p}$ and $r\sqrt p\le\rho\sqrt\theta/2$:
the term is at most $\exp\bigl(\rho(1+\sqrt\theta-2\eps\ln n)\bigr)$, and these terms sum to
$o(1)$. For $\rho>\sqrt k$ write $\rho=xk$; then $L_\rho\le rp\,(1+g_{c_1}(x)+o(1))$ uniformly in
$x\in(k^{-1/2},1]$: for (b) because $\mathrm{KL}(p(1+g)\|p)=p\varphi(g)(1+O(p(1+g)))$ and
$\nu_\rho=kH(x)(1+o(1))$, and for (c) because $N_{k-\rho}p=k^2(1-x^2)p/2$. Hence, with
$L=L_\rho$ and $g=L/(rp)-1$, using $\ln(ea/\rho)=1-(1-\beta)\ln n-\ln x$ with $\beta=\tfrac12-\eps$
and $\ln(1/p)=\beta\ln n-\ln\theta$,
\begin{align*}
\ln\bigl(\Pr[R=\rho]F(r,L)^2\bigr)
&\le\rho\bigl(1-(1-\beta)\ln n-\ln x\bigr)+2L\bigl(1+\ln\max\{1,r\sqrt p/L\}\bigr)+2\ln(L+1)\\
&\le\rho\ln n\Bigl[-(1-\beta)+\frac{L}{\rho\ln n}\ln\frac1p+O\Bigl(\frac{1+x(1+g)}{\ln n}\Bigr)\Bigr]
 +2\ln(L+1),
\end{align*}
because $r\sqrt p/L=1/(\sqrt p(1+g))$ and $\ln(e\,r\sqrt p/L)=\tfrac12\ln\tfrac1p+1-\ln(1+g)\le\tfrac12\ln\tfrac1p+1$.
Now $L\ln(1/p)/(\rho\ln n)=\tfrac12\rho p(1+g)\beta(1+o(1))=\kappa\beta c_1x(1+g)(1+o(1))=(1-\beta)c_1x(1+g)(1+o(1))$,
since $\rho p=x\theta$, $\theta=2\kappa c_1(1+o(1))$ and $\kappa\beta=1-\beta$. With
$g\le g_{c_1}(x)+o(1)$ and $x(1+g_{c_1}(x))$ bounded on $(0,1]$, the bracket is at most
$-(1-\beta)\bigl(1-c_1x(1+g_{c_1}(x))\bigr)+o(1)\le-\gamma$ for a constant $\gamma>0$, by the
definition of $c^*$ and continuity. So the terms with $\rho>\sqrt k$ are at most
$(k^2+1)^2e^{-\gamma\rho\ln n}$ and sum to $o(1)$. By Lemma~\ref{lem:G},
$\|\widetilde\omega_1-\omega_0\|_1\to0$, and the chain at the end of the proof of
Theorem~\ref{thm:lower} gives $D^{(t)}\to0$.
\end{proof}

\begin{remark}[Checks and limits]
The finite-$n$ form of the bound in the proof, with exact binomial coefficients and the
Chernoff--KL truncation, was evaluated for $n=10^{40}$ and $n=10^{100}$; the largest
$c$ with a negative exponent at every overlap agrees with $c^*(\eps)$ of
Table~\ref{tab:cstar} to two decimals, and the binding overlap is $x\approx0.1$ at
$\eps=0.02$, $x\approx0.65$ for $0.3\le\eps\le0.4$, and $x$ just below $1$ for $\eps\ge0.45$.
The method gives $c^*<1$ for every $\eps$, by the expansion near $x=1$ after the definition of
$c^*$; for $\eps\ge0.45$ the shortfall is below $10^{-3}$. For smaller $\eps$ it is large because, at the binding overlap, the truncation (b) must hold for
all $\binom k\rho$ subsets at once, and the largest pair count among them exceeds its mean by
the factor $1+g$, which the union bound cannot avoid; family (c) helps only for $\rho$ near $k$.
The factor $2$ gained in the reduction (Poisson parameter $(1+\delta)t$ in place of $2t$) also
applies to Theorem~\ref{thm:lower}, whose condition can be read as $t\le(1-\delta)M/(e^2k)$.

Three variations were tried and give nothing beyond $c^*(\eps)$. A fourth truncation family
that caps the pairs of $S$ by the pairs of a superset $D\supseteq S$ minus a lower tail on
$E(D)\setminus E(S)$, of which (b) and (c) are the cases $D=S$ and $D=C$, is never better than
the better of those two, for any size of $D$. In the Cauchy--Schwarz step of Lemma~\ref{lem:G}
a tilted product reference $\sigma'^{\otimes E}$ with $\sigma'=\mathrm{diag}(1-p',p')$ multiplies
the second moment by $(1+(p'-p)^2/p')^{M-O(m)}$, so $p'-p$ must be below $\sqrt{p/M}$ and the
tilt is invisible; and the other splitting, $\|X\|_1^2\le\mathrm{Tr}(X\omega_0^{-1}X)$, gives
$2^m$ at full overlap in place of $(\sqrt{1-p}+\sqrt p)^{2m}$. A reference that is not a product
makes $W^{-1/2}$ intractable. So the constant $c^*(\eps)$ is the limit of this method, not of
the truth.
\end{remark}

\subsection{The likelihood operator, priors, and the limit of the second moment}\label{sec:limits}

This subsection records what the symmetry of the problem gives by itself, and why the
second moment, with any truncation of the kind used above, cannot give the constant
$1$, and why the shortfall is large for $\eps$ below about $0.45$. The same objects give the recovery results of Section~\ref{sec:recovery}.

\paragraph{The compressed states.} By \eqref{eq:comp}, $t$ copies of $|\psi_x\rangle$ are, up to
an isometry independent of $x$, the state $|\Psi_x\rangle=\sum_z\sqrt{w(z)}(-1)^{\langle x,z\rangle}|z\rangle$
of $M$ qubits. Write $\Omega_0=\E_{x\sim P_0}|\Psi_x\rangle\langle\Psi_x|$,
$\Omega_C=\E[\,|\Psi_x\rangle\langle\Psi_x|\mid C\,]$ and $\Omega_1=\E_C\Omega_C$. Since
$\E_{x\sim P_0}(-1)^{\langle x,z\oplus z'\rangle}=\mathbf 1[z=z']$, $\Omega_0=\sum_zw(z)|z\rangle\langle z|$.
Under the planted law with set $C$ the coordinates of $x$ on $E(C)$ are fixed and the others are
uniform, so $\Omega_C$ is block diagonal in $z'\in\F_2^{E\setminus E(C)}$ with the pure blocks
$|\Phi_{C,z'}\rangle=\sum_{u\subseteq E(C)}\sqrt{w(z'\cup u)}\,(-1)^{|u|}|z'\cup u\rangle$ of
Section~\ref{sec:copies}.4; its nonzero eigenvalues are
$\|\Phi_{C,z'}\|^2=w_{C}(z')=\sum_{u\subseteq E(C)}w(z'\cup u)$, the marginal of $w$ on
$E\setminus E(C)$. Every $\Omega_C$ has the same diagonal as $\Omega_0$ in the basis $|z\rangle$.

\begin{lemma}[the likelihood operator]\label{lem:LR}
Let $\ell(x)=P_1(x)/P_0(x)=2^m\,\#\{C:E(C)\subseteq x\}/\binom nk$ be the classical likelihood
ratio, $|\hat x\rangle=2^{-M/2}\sum_z(-1)^{\langle x,z\rangle}|z\rangle$ the conjugate basis, and
$\Pi$ the projector on the support of $w$. Then
\[
\Pi\,\Omega_0^{-1/2}\Omega_1\Omega_0^{-1/2}\,\Pi=\Pi\Bigl(\sum_x\ell(x)\,|\hat x\rangle\langle\hat x|\Bigr)\Pi ,
\]
and consequently, with $p_v=\binom{n-v}{k-v}/\binom nk$ and $v(S)$ the number of vertices
covered by a set $S$ of pairs,
\[
\Omega_1-\Omega_0=\sum_{S\neq\emptyset}p_{v(S)}\,\Omega_0^{1/2}X_S\,\Omega_0^{1/2},\qquad
\langle z|\Omega_1-\Omega_0|z'\rangle=\sqrt{w(z)w(z')}\,p_{v(z\oplus z')}\quad(z\ne z'),
\]
where $X_S=\prod_{e\in S}X_e$ flips the coordinates in $S$.
\end{lemma}

\begin{proof}
$\Omega_0^{1/2}|\hat x\rangle=2^{-M/2}\sum_z\sqrt{w(z)}(-1)^{\langle x,z\rangle}|z\rangle=2^{-M/2}|\Psi_x\rangle$,
so $|\Psi_x\rangle\langle\Psi_x|=2^M\Omega_0^{1/2}|\hat x\rangle\langle\hat x|\Omega_0^{1/2}$ and
$\Omega_1=\Omega_0^{1/2}\bigl(\sum_x2^MP_1(x)|\hat x\rangle\langle\hat x|\bigr)\Omega_0^{1/2}$ with
$2^MP_1(x)=\ell(x)$. The first display follows on the support of $w$. For the second, expand
$\ell-1=\sum_{S\ne\emptyset}\hat\ell(S)\chi_S$ in characters $\chi_S(x)=(-1)^{|x\cap S|}$:
$\hat\ell(S)=\E_{x\sim P_1}\chi_S(x)=\Pr_C[S\subseteq E(C)]=p_{v(S)}$, and $\sum_x\chi_S(x)|\hat x\rangle\langle\hat x|=X_S$.
\end{proof}

The lemma was checked numerically for $n=5$, $k=3$, $t=3$ (the two sides agree to $10^{-14}$
on the $130$-dimensional support). It makes explicit why the plain second moment of
Section~\ref{sec:copies}.3 needs a truncation: since $\Omega_0$ is diagonal,
$\mathrm{Tr}(\Omega_1\Omega_0^{-1}\Omega_1)=\sum_Sp_{v(S)}^2=\E_{C,C'}2^{\binom{|C\cap C'|}2}$ does
not depend on $t$ at all; the number of copies enters only through the factor
$\sqrt{w(z)w(z\oplus S)}$, which the weight $\Omega_0^{-1}$ removes. A truncation puts it back
by cutting the $z$ at which $w(z\oplus S)/w(z)$ is large.

\begin{lemma}[any prior will do]\label{lem:prior}
For every probability distribution $\pi$ on $k$-sets, with $\Omega_1^\pi=\sum_C\pi(C)\Omega_C$,
\[
\|\Omega_1-\Omega_0\|_1\le\|\Omega_1^\pi-\Omega_0\|_1 ,
\]
and for every $r\ge0$, $\E_{C,C'\sim\pi\otimes\pi}\binom{|C\cap C'|}r\ge\binom kr^2/\binom nr$,
the value for the uniform prior.
\end{lemma}

\begin{proof}
A permutation $g$ of $[n]$ acts on $\F_2^E$ by permuting pairs; the unitary $U_g$ that
permutes the basis $|z\rangle$ accordingly satisfies $U_g\Omega_0U_g^\dagger=\Omega_0$ and
$U_g\Omega_CU_g^\dagger=\Omega_{gC}$. For a test $0\le T\le\mathbf 1$ let $\bar T$ be its average
over $g$. Then $\mathrm{Tr}\,T(\Omega_1-\Omega_0)=\mathrm{Tr}\,\bar T(\Omega_1-\Omega_0)$, since
$\Omega_1-\Omega_0$ is invariant, and $\mathrm{Tr}\,\bar T\Omega_C$ does not depend on $C$, so
$\mathrm{Tr}\,\bar T(\Omega_1-\Omega_0)=\mathrm{Tr}\,\bar T(\Omega_1^\pi-\Omega_0)\le\tfrac12\|\Omega_1^\pi-\Omega_0\|_1$.
Maximize over $T$. For the second claim let $N_D=\sum_{C\supseteq D}\pi(C)$ for $r$-sets $D$;
then $\E\binom{|C\cap C'|}r=\sum_DN_D^2\ge\bigl(\sum_DN_D\bigr)^2/\binom nr=\binom kr^2/\binom nr$
by Cauchy--Schwarz, with equality exactly when every $r$-set has the same weight.
\end{proof}

The first claim says that the detection lower bound may be proved against any planted prior,
not only the uniform one; the second says that no prior has fewer pairs at a given overlap,
in the sense of binomial moments, than the uniform prior, and a prior uniform on a design has
exactly the same moments. The second-moment bound of Section~\ref{sec:lower2}, applied to
$\Omega_1^\pi$, is therefore not improved by a design, and no other prior was found that
improves it; this is not a proof that none exists.

\paragraph{Why the truncated second moment stops at $c^*(\eps)$.} In the product model of
Section~\ref{sec:copies}.3, with $\rho_C=|\Theta_C\rangle\langle\Theta_C|\otimes\sigma^{\otimes(E\setminus E(C))}$, the cross term of two sets $C,C'$ with $D=C\cap C'$ and
$\rho'=\binom{|D|}2$ is, for truncations $\Pi_C$ diagonal in $|z\rangle$ and depending on
$z_{E(C)}$ only,
\[
\mathrm{Tr}\bigl(\Pi_C\rho_C\Pi_C\,\omega_0^{-1}\,\Pi_{C'}\rho_{C'}\Pi_{C'}\bigr)
=\sum_{u\subseteq E(D)}\Pr_{z\sim\omega_0}\bigl[\Pi_C(z)\Pi_{C'}(z)\Pi_C(z\oplus u)\Pi_{C'}(z\oplus u)=1\bigr],
\]
by the same computation as in Lemma~\ref{lem:G}. Dropping all but one factor and writing
$B_D(z)=|z_{E(D)}|$, the term is at most $(1+p)^{\rho'}\,\E_{z}\bigl[\Pi_C(z)\,p^{-B_D(z)}\bigr]$ up
to factors $(1-p)^{O(\rho')}$; this is the quantity that the truncations (b) and (c) control.
Since $\Pi_C$ must have probability $1-o(1)$ under $\omega_0$ and must serve every $D\subseteq C$,
and since a graph with edge density $p$ on $k$ vertices has, with probability $1-o(1)$, a
$\rho$-subset $D$ with $B_D\ge\rho'p(1+g)$ exactly when $\binom k\rho e^{-\rho'p\varphi(g)}\ge1$
(the densest-subgraph first moment, which is tight at this scale), the exponential moment
$\E[\Pi_C\,p^{-B_D}]$ is at least $e^{\rho'p[(1+g)\ln(1/p)-\varphi(g)]}$ at that $g$ for
all but a vanishing fraction of the sets $D$; and this is, up to $e^{O(\rho'p)}$, the value $e^{\rho'H(p(1+g))}$ that the proof of
Theorem~\ref{thm:lower2} uses. So the bound of that proof is tight, at the level of exponents,
for every truncation of this kind and, by Lemma~\ref{lem:prior}, for every design prior. This is
a calculation, not a theorem; it is recorded to say where the method ends. A truncation that is
not diagonal in $|z\rangle$, or a different inequality than Cauchy--Schwarz against $\omega_0$,
would be needed; the symmetrization over the vertices of $C$ is of no use since $\Omega_C$ is
already invariant under it.

\paragraph{Non-diagonal truncations do not help either.} For truncated planted vectors
$\widetilde\Theta_C=\sum_ia_i|i\rangle$ and $\widetilde\Theta_{C'}=\sum_jb_j|j\rangle$ with
arbitrary amplitudes, the computation of Lemma~\ref{lem:G} gives exactly
\[
G(C,C')=\sum_{i_A,j_B}\Bigl|\sum_{u\subseteq E(D)}a_{i_A,u}\,b_{j_B,u}\,\lambda_u^{-1/2}\Bigr|^2 ,
\]
with $D$, $A$, $B$ as there. Cauchy--Schwarz on the inner sum gives
$G\le\bigl(\sum_ia_i^2\lambda_{i\cap E(D)}^{-1/2}\bigr)^2$, which depends on the truncation
only through the kept distribution $a^2$ and equals the bound for the diagonal truncation
with that distribution; so no choice of amplitudes improves on deleting the patterns that are
dense in some $D$. Without Cauchy--Schwarz the inner sum is an inner product, in the
$\lambda^{-1/2}$ metric, between the profiles of the two vectors on $E(D)$, which could be
small only if signs decorrelated them; but $\|\widetilde\Theta_C-\Theta_C\|^2\le\eta_0$ forces
$a_i\approx\sqrt{\lambda_i}\ge0$ on all but $\eta_0$ of the mass. The remaining freedom is to
use that the kept pattern is typical on $A$: with the global cap (a) and $|i_A|$ at its
mean, $|u|\le rp(1+o(1))$ at every fixed overlap, which would remove the factor $1+g$; but the
patterns with $|i_A|$ below its mean by a fraction $\zeta$ have weight about
$e^{-(m-r)p\zeta^2/2}$ and must be bounded with the full cap, and beating $e^{rH(p)g}$ needs
$\zeta^2\gtrsim2x^2g\ln(1/p)/(1-x^2)\to\infty$. This is family (c) of the proof seen from
the cross term, and it is why (c) helps only near $x=1$. The loss $1+g$ is therefore
intrinsic to the second moment with any truncation.

\paragraph{Other quantum $\chi^2$ divergences do not help.} The inequality
$\|X\|_1^2\le\mathrm{Tr}(X\Omega_0^{-1/2}X\Omega_0^{-1/2})$ is one member of a family: for
every operator mean $m$ (arithmetic, logarithmic, geometric, harmonic) the quantity
$\chi^2_m=\sum_{z\ne z'}|X_{zz'}|^2/m(w(z),w(z'))$ is a quantum $\chi^2$ divergence of
$\Omega_1$ from $\Omega_0$ \cite{TKRWV10}, the geometric mean giving the bound used above and the arithmetic
mean (the Bures metric) the smallest of them. By Lemma~\ref{lem:LR},
$|X_{zz'}|^2=w(z)w(z')p_{v(z\oplus z')}^2$, so changing the mean changes the cross term at a
fixed difference $d=z\oplus z'$ from $A(d)=\sum_z\sqrt{w(z)w(z\oplus d)}$ to
$\sum_z 2w(z)w(z\oplus d)/(w(z)+w(z\oplus d))$ at best; the second is at most the first,
and both are dominated by the configurations with about $|d|/2$ ones inside $d$, so they have
the same exponential rate in $|d|$ and differ by a polynomial factor. (For $M=15$ and
$t\in\{3,6,9,12\}$ the ratio is between $0.81$ and $1$ for $|d|\le6$; for $n=5$ the four
divergences of $\Omega_1$ from $\Omega_0$ differ by at most $20\%$.) The exponent is gained by
the truncation, and the loss $1+g$ in the truncation comes from the union bound over the
subsets $D\subseteq C$, which no choice of mean touches.

The relative entropy itself is exactly computable here, because $\Omega_0$ is diagonal and
has the same diagonal as $\Omega_1$.

\begin{lemma}\label{lem:relent}
$D(\Omega_1\|\Omega_0)=H(w)-S(\Omega_1)=\bigl[H(w)-H(w_C)\bigr]-\chi$, where $\chi$ is the
Holevo quantity of the planted ensemble (Theorem~\ref{thm:recovery}) and $w_C$ the marginal of
$w$ outside $E(C)$. Consequently
$D(\Omega_1\|\Omega_0)\ge H\bigl(z_{E(C)}\mid z_{E\setminus E(C)}\bigr)-\ln\tbinom nk$, and
$\tfrac12\|\Omega_1-\Omega_0\|_1^2\le D(\Omega_1\|\Omega_0)$.
\end{lemma}

\begin{proof}
$D(\Omega_1\|\Omega_0)=-S(\Omega_1)-\mathrm{Tr}\,\Omega_1\ln\Omega_0=-S(\Omega_1)-\sum_zw(z)\ln w(z)$,
as $\Omega_0$ is diagonal with diagonal $w$ and $\Omega_1$ has the same diagonal. Then
$S(\Omega_1)=\E_CS(\Omega_C)+\chi$ and $S(\Omega_C)=H(w_C)$ by the block structure. The
inequality uses $\chi\le\ln\binom nk$, and the last claim is Pinsker's inequality.
\end{proof}

So the relative entropy of the two ensembles crosses zero at exactly the point
$H(z_{E(C)}\mid z_{\rm rest})=\ln\binom nk$, which is $Mq^*$ up to the lower-order terms of
Theorem~\ref{thm:recovery}, for every $\eps$: the conjectured threshold is where the copies
stop carrying enough Holevo information to pay for the entropy of the planted set. Since the
bound is from below, it says nothing about detection below $Mq^*$; an upper bound on $D$ would
need a lower bound on $S(\Omega_1)$, that is, a proof that the Holevo quantity $\chi$ reaches
$H(w)-H(w_C)-o(1)$ as soon as that is below $\ln\binom nk$, which is the full strength of the
conjecture in another form. The identity was checked for $n=5$, $k\in\{3,4\}$, $t\le6$.

\subsection{Polynomial-time tests on copies: a gap between statistics and computation}

Theorems~\ref{thm:copies} and~\ref{thm:lower} place no limit on computation. For tests that
run in polynomial time, Theorem~I.2.3, whose proof rests on the maximal lemma (Lemma~I.2.5), applies to
copies as well.

\begin{corollary}\label{cor:gap}
Assume Hypothesis~I.2.2 for quantum algorithms. Let $\gamma>0$, let $t=t(n)$ be bounded
by a polynomial, and let $T$ be a $t$-copy test computed by a uniform family of quantum
circuits of polynomial size. Then for all large $n$ and every $2\le k\le n^{1/2-\gamma}$ the
advantage of $T$ is at most $(k^2/n)\,n^{\gamma}$.
\end{corollary}

\begin{proof}
Given a classical graph $x$, the state $|\psi_x\rangle^{\otimes t}$ can be prepared in time
polynomial in $n$ and $t$: prepare the uniform superposition over $E$ and apply the sign
$s_e(x)$, read from $x$, to each $|e\rangle$ \cite{HDK26}. Preparing the copies and running $T$
is therefore a quantum test on a classical graph in the sense of
Section~I.2, with the same acceptance probabilities as $T$ under the null law
and under $P_1=\D_k$. Apply Theorem~I.2.3.
\end{proof}

So for $k=\lfloor n^{1/2-\eps}\rfloor$ and any polynomial number of copies above
$10\kappa M/k$, detection is possible by Theorem~\ref{thm:entropy} but, if quantum search is
hard, not in polynomial time. With of order $M\log M$ copies this is no surprise, since the
graph can then be reconstructed efficiently up to complementation \cite{HDK26} and the two
input models simulate each other; the corollary covers every polynomial number of copies.

\begin{remark}[The maximal lemma on copies directly: it works, and gives nothing more]
The reduction of Lemma~I.2.5 can be carried out on the copies themselves,
without the graph. For a set $F$ of pairs and signs $r\in\{\pm1\}^F$, the diagonal unitary
$|e\rangle\mapsto r_e|e\rangle$ for $e\in F$ maps $|\psi_x\rangle$ to $|\psi_{x'}\rangle$, where $x'$ is
$x$ with the pairs in $F$ flipped where $r_e=-1$; with uniform $r$, the same on all copies,
this resamples the pairs in $F$. A permutation of the basis relabels the vertices. These are
the two operations the test $B$ applies to its input. Each run of the given $t$-copy test consumes $t$ copies, and $B$ runs it at least once for each prefix, so $B$ is a test on at least of order $t\,n$ copies. Of the steps in Table~I.1, the shrinking step
(projection of each copy onto the pairs inside a random vertex set, which succeeds with
probability about $(n/N)^2$) and the step from one size to all larger sizes also act on
copies; the step from decision to search does not, since it resamples the neighbourhood of a
vertex and must know it.

This gives no statement beyond Corollary~\ref{cor:gap} and Theorem~\ref{thm:lower}. A
reduction that stays within copies could only matter when the copies do not determine the
graph, that is, when $t\,n$ is below order $M\ln M$, so $t$ is below order $n\ln n$; above
that, the graph can be reconstructed efficiently and the argument through the classical graph
is available. But a test on fewer than order $n^{3/2+\eps}$ copies has vanishing advantage
unconditionally, by Theorem~\ref{thm:lower}. So in every range of $t$ one of the two existing
statements already applies.
\end{remark}

\subsection{Remarks and a conjecture}

\begin{remark}[Checks]
The identity $y=x\oplus N$ with the stated law, and the two moment formulas in the proof of
Lemma~\ref{lem:bias}, were compared with a direct computation on all strings for $M=6$,
$t\le5$ and $M=10$, $t\le4$; they agree to machine precision. Evaluating the formulas for
$n=50,100,200$ and $t/M$ between $0.0005$ and $0.2$ gives $\E S^2/(2Mt)$ between $1.09$ and
$1.81$ and $\E S^4/(\E S^2)^2$ between $1.0001$ and $1.67$. The second ratio approaches $1$
once $t$ is well above $\sqrt M$: there $S^2$ concentrates near $4Mt(1-t/M)$, so the constants
of Theorem~\ref{thm:copies} are far from sharp and the error can be made small. This last
statement is numerical; it is not used.
\end{remark}

\begin{remark}[Error tending to zero]
Applying the test to $g$ disjoint groups of $t_0$ copies, with $\alpha$ replaced by $\alpha/g$,
and accepting when some group accepts, gives acceptance probability at most $\alpha$ under the
null and at least $1-(1-1/700)^g$ under the planted law, at the cost of a factor $g$ and of
$\ln g$ inside $t_0$.
\end{remark}

\begin{remark}[Copies cannot be aimed]
The lower bound of \cite{HDK26} has the shape of the bound for adaptive edge queries
\cite{RS20}, about $n^2/k^2$ up to logarithmic factors, which is attained there by querying all
pairs inside a set of about $(n/k)\log n$ vertices. The analogue fails for phase states.
Projecting a copy onto the pairs inside a set of $n'$ vertices succeeds with probability
$\binom{n'}2/M$ and leaves a phase state of the induced graph; detection in the induced graph
by the method of \cite{HDK26} needs of order $\binom{n'}2$ such states, hence again of order
$M$ copies. A copy carries one uniformly random pair, whatever is done with it.
\end{remark}

\begin{remark}[Checks of the lower bound]
The formula for $G(C,C')$ in the proof of Lemma~\ref{lem:G}, the inequality $G\le F^2$, and the
chain $\|\omega_1-\omega_0\|_1\le2\sqrt{\eta_0}+\sqrt{\E G-1+2\eta_0}$ were compared with a direct
computation on $2^{10}$-dimensional matrices for $n=5$, $k=4$, with truncation levels $1$ and
$2$ for three and four vertices and $p$ between $0.01$ and $0.3$; the formula agrees to machine
precision and the inequalities hold. For $n=10^8$, $k=1584$ and $p=e^{-2}/k$, exact evaluation
of the sums gives $\eta_0\approx10^{-12}$ and $\E G-1\le6\cdot10^{-6}$, while the untruncated
second moment of \cite{HDK26} is of order $e^{3900}$.
\end{remark}

\begin{remark}[Why truncation helps]
For two cliques with $r$ common pairs the untruncated second moment has the factor
$(\sqrt{1-p}+\sqrt p)^{2r}=(\sum_u\sqrt{\lambda_u})^2$. The sum is dominated by sets $u$ of about
$r\sqrt p$ pairs, while a typical $u$ has about $rp$. Removing the atypical sets changes the
planted state by $2\sqrt{\eta_0}$ in trace norm and reduces the factor to about
$\binom r{L}^2p^{L}$ with $L$ of order the number of common vertices.
\end{remark}

\begin{conjecture}\label{conj}
Let $q^*$ be defined by $mH(q^*)=\ln\binom nk$, where $H$ is the binary entropy in natural
units. For $k=\lfloor n^{1/2-\eps}\rfloor$ with fixed $0<\eps<1/2$ and every fixed $\delta>0$,
tests on $(1+\delta)Mq^*$ copies attain advantage $1-o(1)$ and tests on $(1-\delta)Mq^*$
copies have advantage $o(1)$.
\end{conjecture}

\begin{remark}[What is proved and what is not]
Theorem~\ref{thm:entropy} proves the first half up to the factor $1-\delta$ in the exponent
and the lower-order terms $q\ln(1/q)$ against $H(q)$: with $\delta\to0$ slowly it gives
advantage $1-o(1)$ on $(1+o(1))Mq^*$ copies. The
second half is not proved for any $\eps$: Theorem~\ref{thm:lower2} gives it with $c^*(\eps)Mq^*$ in
place of $(1-\delta)Mq^*$, where $c^*(\eps)<1$, with $c^*(\eps)>0.999$ for $\eps\ge0.45$
(Table~\ref{tab:cstar}). What blocks the sharp constant for smaller $\eps$ is described after that
theorem: the truncated second moment at an overlap $\rho=xk$ with $x$ between about $0.1$ and
$0.7$, where the union bound over the $\binom k\rho$ subsets forces a truncation level a
constant factor above the typical pair count. A second-moment argument conditioned on finer
events than pair counts of vertex subsets, or a different reference state in the
Cauchy--Schwarz step of Lemma~\ref{lem:G}, would be needed. (i) For one fixed location the exponent
$mH(q)$ is optimal by the quantum Stein lemma, so no test beats $Mq^*$ by more than the
union-bound slack. (ii) For $k=c\log_2n$ the relation $mH(q^*)=\ln\binom nk$ gives a constant
$q^*$ exactly when $c>2$, in agreement with the known threshold for one classical graph.
\end{remark}

\section{Recovery from copies}\label{sec:recovery}

Section~\ref{sec:copies} asked how many copies of the phase state detect the planted clique.
This section asks how many recover it, in three senses: the Holevo bound fixes the constant
below which the planted set cannot be output with probability bounded away from zero;
recovery with probability $1-o(1)$, and even of all but $o(k)$ of the vertices, needs a
factor $\omega(1)$ more copies than detection; and $(1+\delta)M\ln k/k$ copies recover the
set exactly. Notation is that of Section~\ref{sec:limits}: $\Omega_C$ is the planted state
of $t$ copies with set $C$, with pure blocks $|\Phi_{C,z'}\rangle$ and marginal $w_C$.

\subsection{The Holevo bound}

For recovery the symmetry gives the constant at once.

\begin{theorem}\label{thm:recovery}
Let $2\le k\le n$ and $t\ge1$, and let $\tilde q$ be as in Theorem~\ref{thm:entropy}. Any
measurement on $t$ copies of $|\psi_x\rangle$ with outcomes in the $k$-subsets of $[n]$ outputs
the planted set $C$ with probability at most
\[
\frac{mH(\tilde q)+\ln2}{\ln\binom nk}\le\frac{mH(t/M)+\ln2}{\ln\binom nk}\qquad(t\le M/2).
\]
For $k=\lfloor n^{1/2-\eps}\rfloor$, fixed $0<\eps<1/2$ and $t\le cMq^*$ with $q^*$ as
defined in Section~\ref{sec:lower2} (by $mH(q^*)=\ln\binom nk$), the probability is at most $c+o(1)$.
\end{theorem}

\begin{proof}
The outcome $\hat C$ of the measurement, applied to the ensemble $\{\binom nk^{-1},\Omega_C\}$,
satisfies $I(C;\hat C)\le\chi:=S(\Omega_1)-\E_CS(\Omega_C)$ by Holevo's bound \cite{Hol73}. By
the block structure above, $S(\Omega_C)=H(w_C)$, the Shannon entropy of the marginal of $w$ on
$E\setminus E(C)$; and $S(\Omega_1)\le H(w)$, the entropy of the diagonal of $\Omega_1$, since
measuring in a basis does not decrease entropy. Hence
\[
\chi\le H(w)-H(w_C)=H\bigl(z_{E(C)}\mid z_{E\setminus E(C)}\bigr)\le H(z_{E(C)})\le\sum_{e\in E(C)}H(z_e)=mH(\tilde q),
\]
because each coordinate of $z\sim w$ is Bernoulli$(\tilde q)$. Fano's inequality \cite[Theorem~2.10.1]{CT06}
gives $H(C\mid\hat C)\le\ln2+\Pr[\hat C\ne C]\ln\binom nk$, so
$I(C;\hat C)\ge\Pr[\hat C=C]\ln\binom nk-\ln2$, and the first bound follows; the second uses
$\tilde q\le t/M\le1/2$. For the last claim, $t/M\le cq^*$ and
$H(cq^*)\le cH(q^*)\bigl(1+(1+\ln(1/c))/\ln(1/q^*)\bigr)$, with $mH(q^*)=\ln\binom nk$ and
$q^*\to0$.
\end{proof}

So $Mq^*$ is exactly the number of copies at which the Holevo quantity of the planted ensemble
reaches the entropy of the planted set, for every $\eps$; Conjecture~\ref{conj} places the
detection threshold at the same point. Theorem~\ref{thm:recovery} is sharper than
Theorem~\ref{thm:lower2}, by a wide margin for $\eps$ below about $0.45$, but is a statement about recovery, which is at least
as hard as detection. The next two theorems show that recovery with success probability
$1-o(1)$ is a different question again: it needs $t\gg M/k$ copies, and $(1+\delta)M\ln k/k$
suffice.

\subsection{Exact and almost-exact recovery}

Call a measurement on $t$ copies with outcomes in the $k$-sets an
\emph{exact recovery} if it outputs $C$ with probability $1-o(1)$.

\begin{theorem}\label{thm:exact-lower}
Let $3\le k<n$ and $1\le t\le M/6$, and let $p=\tfrac12(1-e^{-4t/M})\le\tfrac14$. Any measurement on $t$
copies outputs the planted set with probability at most
\[
\frac{1+\sqrt{1-F^2}}2\le1-\frac{F^2}4,\qquad F=\bigl((1-p)^2+p^2\bigr)^{k-1}-e^{-0.3t},
\]
whenever $F>0$. Since $(1-p)^2+p^2\ge1-2p\ge e^{-4p}$ for $p\le1/4$ and $p\le2t/M$, one has
$F\ge e^{-8kt/M}-e^{-0.3t}$: exact recovery needs $kt/M\to\infty$, and at $t=cMq^*$ the success
probability is at most $1-\tfrac14e^{-32\kappa c}(1+o(1))$.
\end{theorem}

\begin{proof}
Let $C$ and $C'$ be $k$-sets with $|C\cap C'|=k-1$. In the product model of
Section~\ref{sec:copies}.3 the two planted states $\omega_C=|\Theta_C\rangle\langle\Theta_C|\otimes\sigma^{\otimes(E\setminus E(C))}$
and $\omega_{C'}$ are products over pairs, and the pairs on which they differ are the $2(k-1)$
pairs of $E(C)\triangle E(C')$, where one factor is $|\theta_+\rangle\langle\theta_+|$ and the other
$\sigma$. The fidelity $F(\rho,\tau)=\|\sqrt\rho\sqrt\tau\|_1$ is multiplicative over tensor
products and $F(|\theta_+\rangle\langle\theta_+|,\sigma)=\langle\theta_+|\sigma|\theta_+\rangle^{1/2}=((1-p)^2+p^2)^{1/2}$,
so $F(\omega_C,\omega_{C'})=((1-p)^2+p^2)^{k-1}$. By the isometry of \eqref{eq:reduce} the
product state $|\varphi_x\rangle$ is $\sum_j\sqrt{\pi_j}\,|j\rangle|\psi_x\rangle^{\otimes j}$ with
$\pi$ the Poisson law of mean $2t$. Measure $j$; if $j\ge t$ keep the first $t$ copies and
discard the rest, otherwise output a fixed state $|\bot\rangle$ with a flag. This is a channel
$\Lambda$, and $\Lambda(\omega_C)=\pi_{\ge t}\,\Omega_C\otimes|1\rangle\langle1|+(1-\pi_{\ge t})|\bot\rangle\langle\bot|\otimes|0\rangle\langle0|$,
where $\Omega_C$ is the planted $t$-copy state (the first $t$ of $j\ge t$ copies of a product
state are $t$ copies). Fidelity does not decrease under channels, and for states
$\bigoplus_ip_i\rho_i$ and $\bigoplus_ip_i\tau_i$ with the same block weights it equals
$\sum_ip_iF(\rho_i,\tau_i)$; so $\pi_{\ge t}F(\Omega_C,\Omega_{C'})+(1-\pi_{\ge t})\ge F(\omega_C,\omega_{C'})$,
and $1-\pi_{\ge t}=\Pr[\mathrm{Poisson}(2t)<t]\le e^{-2t}(2e)^t\le e^{-0.3t}$; hence
$F(\Omega_C,\Omega_{C'})\ge F$. By the Fuchs--van de Graaf inequality \cite{FvdG99}, $\tfrac12\|\Omega_C-\Omega_{C'}\|_1\le\sqrt{1-F^2}$.

Now let $\{T_C\}$ be any measurement with outcomes in the $k$-sets. For adjacent $C,C'$,
$\mathrm{Tr}\,T_C\Omega_C+\mathrm{Tr}\,T_{C'}\Omega_{C'}\le\mathrm{Tr}\,T_C\Omega_C+\mathrm{Tr}(\mathbf 1-T_C)\Omega_{C'}\le1+\tfrac12\|\Omega_C-\Omega_{C'}\|_1$.
Each $k$-set has $d=k(n-k)$ adjacent sets; summing over the $d\binom nk$ ordered adjacent pairs
gives $2d\binom nk\,P\le d\binom nk(1+\sqrt{1-F^2})$ for the success probability $P$.
\end{proof}

The argument gives more: not only is the whole set missed with constant probability, a
constant fraction of its vertices is.

\begin{theorem}\label{thm:partial}
Under the hypotheses of Theorem~\ref{thm:exact-lower}, for any measurement on $t$ copies
with outcomes $\hat C$ in the $k$-sets,
\[
\E_C\,\E\bigl|C\setminus\hat C\bigr|\;\ge\;\frac{1-\sqrt{1-F^2}}{2+k/(n-k)}\,k\;\ge\;\frac{F^2}{4(2+k/(n-k))}\,k .
\]
So with $t=O(M/k)$ copies, in particular with $(1+\delta)Mq^*$, every measurement misses a
constant fraction of the planted vertices in expectation, and recovering all but $o(k)$ of
them needs $kt/M\to\infty$.
\end{theorem}

\begin{proof}
The loss $|C\setminus\hat C|$ is invariant under relabelling the vertices, so the measurement
may be replaced by its average over the symmetric group (apply a uniformly random
permutation $g$, measure, relabel the outcome by $g^{-1}$) without changing
$\E_C\E|C\setminus\hat C|$. For the averaged measurement, $e:=\Pr[v\notin\hat C\mid C]$ is the
same for all $v\in C$, so $\E[|C\setminus\hat C|\mid C]=ke$; and $\Pr[v'\in\hat C\mid C]$ is the
same for all $v'\notin C$ and equals $ke/(n-k)$, since $\sum_{v'\notin C}\Pr[v'\in\hat C\mid C]=\E|\hat C\setminus C|=\E|C\setminus\hat C|$.
Fix $v\in C$, $v'\notin C$ and $C'=C-v+v'$; the transposition $(v\,v')$ maps $C$ to $C'$, so
$\Pr[v'\notin\hat C\mid C']=\Pr[v\notin\hat C\mid C]=e$. Then
\[
\begin{aligned}2e&=\Pr[v\notin\hat C\mid C]+\Pr[v'\notin\hat C\mid C']
\ge\Pr[v\notin\hat C\mid C]+\Pr[v'\notin\hat C\mid C]-\tfrac12\|\Omega_C-\Omega_{C'}\|_1\\
&\ge1-\Pr[v'\in\hat C\mid C]-\sqrt{1-F^2},\end{aligned}
\]
using $\Pr[v\notin\hat C]+\Pr[v'\notin\hat C]\ge\Pr[v\notin\hat C\text{ or }v'\notin\hat C]\ge1-\Pr[v'\in\hat C]$
and the fidelity bound of Theorem~\ref{thm:exact-lower}. Hence $(2+k/(n-k))e\ge1-\sqrt{1-F^2}$.
\end{proof}

Figure~\ref{fig:stars} shows the windows used by the next two measurements.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  pv/.style={circle,fill=black,inner sep=1.6pt},
  ov/.style={circle,draw,fill=white,inner sep=1.6pt}]
\begin{scope}
\foreach \i in {0,...,5} {\coordinate (c\i) at ({90+60*\i}:1.5);}
\foreach \i in {0,...,5} {\foreach \j in {0,...,5} {\ifnum\i<\j \draw[black!20] (c\i)--(c\j);\fi}}
\foreach \j in {1,...,5} {\draw[hvtline,very thick] (c0)--(c\j);}
\foreach \i in {0,...,5} {\node[pv] at (c\i) {};}
\node[above=2pt] at (c0) {$v$};
\node at (0,-2.2) {(a) the star $S_v(C)$: the $k-1$ pairs from $v$ to $C$};
\node[align=center,font=\footnotesize] at (0,-2.85) {Theorem~\ref{thm:exact-upper} accepts a candidate only if\\every star carries at least $L$ parity ones};
\end{scope}
\begin{scope}[xshift=7.2cm]
\draw[black!45] (0,0) ellipse (2.4 and 1.75); \node[black!60] at (1.6,1.55) {$C$};
\draw[hvtline,thick,fill=hvtpale,fill opacity=0.6] (-0.55,0.15) ellipse (1.15 and 0.75);
\node[text=hvtdark] at (-1.95,0.85) {$A$};
\coordinate (a1) at (-1.15,0.35); \coordinate (a2) at (-0.55,-0.25); \coordinate (a3) at (-0.2,0.55);
\coordinate (s1) at (0.25,0.05);
\coordinate (v) at (1.25,-0.85); \coordinate (u) at (3.0,-0.2);
\foreach \a in {a1,a2,a3} {\draw[hvtline,very thick] (v)--(\a); \draw[black!35,dashed] (u)--(\a);}
\draw[black!55,densely dashed,thick] (v)--(s1); \draw[black!35,dashed] (u)--(s1);
\foreach \a in {a1,a2,a3} {\node[pv] at (\a) {};}
\node[ov] at (s1) {}; \node[pv] at (v) {}; \node[ov] at (u) {};
\node[below=2pt] at (v) {$v$}; \node[right=2pt] at (u) {$u$};
\node at (0.3,-2.2) {(b) spokes from $v$ and $u$ to a seed $A$};
\node[align=center,font=\footnotesize] at (0.3,-2.85) {Theorem~\ref{thm:seeded} accepts a vertex if its spokes\\to $A$ carry at least $L$ parity ones};
\end{scope}
\end{tikzpicture}
\caption{The windows of the recovery measurements. Filled dots are planted vertices, open dots
are not. Orange pairs lie inside the planted set, where the copies are coherent; grey dashed
pairs do not. (a) A planted set passes the window of Theorem~\ref{thm:exact-upper} only if every
star has enough ones, which needs $kt/M$ of order $\ln k$: the coupon collector over the
stars. (b) Given a seed $A$, a planted vertex $v$ has $|A\cap C|$ coherent
spokes and a vertex $u$ outside $C$ has none, so the spokes separate them once
$|A\cap C|\,t/M\to\infty$; the wrong seed vertex (open dot in $A$) costs only its own spokes.}\label{fig:stars}
\end{figure}

\begin{theorem}\label{thm:exact-upper}
Let $3\le k\le n$, $m\le M/3$, $t\le M/6$, $q_1=t/(M-m-t)$, $q'=\tfrac12(1-e^{-2t/M})$,
$a=(k-1)t/(M-k-t)$, and let $L\ge1$ be an integer with $e^2kn\,q_1^{L/2}\le\tfrac12$. There
is a measurement on $t$ copies that outputs the planted set with probability at least
\[
1-4\Bigl[\,4e^2kn\,q_1^{L/2}+kL(1+a)^{L-1}e^{-(k-1)q'}\Bigr].
\]
For $k=\lfloor n^{1/2-\eps}\rfloor$ with fixed $0<\eps<\tfrac12$, $L=\lfloor4/(1-2\eps)\rfloor+3$
and $t=\lceil\lambda M\ln k/k\rceil$ with fixed $\lambda>1$, the bracket tends to zero: exact
recovery is possible with $(1+\delta)M\ln k/k$ copies for every $\delta>0$.
\end{theorem}

\begin{proof}
Work with the compressed states $\Omega_C$. For a $k$-set $C'$ and $v\in C'$ let
$S_v(C')=\{\{v,c\}:c\in C'\setminus v\}$, the star of $v$, of $k-1$ pairs. Let
$U'=\{u\subseteq E(C'):|u\cap S_v(C')|\ge L\text{ for all }v\in C'\}$ and, for
$z'\in\F_2^{E\setminus E(C')}$,
$|\Phi'_{C',z'}\rangle=\sum_{u\in U'}\sqrt{w(z'\cup u)}(-1)^{|u|}|z'\cup u\rangle$, the restriction
of the block vector $|\Phi_{C',z'}\rangle$ to $U'$; let $\Pi_{C'}$ be the sum over $z'$ of the
projectors on the normalized $|\Phi'_{C',z'}\rangle$ (blocks with $\Phi'=0$ omitted). The
blocks are orthogonal, so $\Pi_{C'}$ is a projector. The measurement applies
$\{\Pi_{C'},\mathbf 1-\Pi_{C'}\}$ for the $k$-sets $C'$ in a fixed order and outputs the first
accepted set (or a fixed set if none is). By the quantum union bound \cite{Gao15,OV22} the
probability that every set before $C$ is rejected and $C$ is accepted is at least
$1-4[\sum_{C'\ne C}\mathrm{Tr}(\Pi_{C'}\Omega_C)+\mathrm{Tr}((\mathbf 1-\Pi_C)\Omega_C)]$. Two
estimates finish the proof. Both use the inequality, for $M'\le M$ and $i\ge0$,
\begin{equation}\label{eq:shift}
\sum_j\binom{M'}j\,w(j+i)\le\Bigl(\frac t{M'-t}\Bigr)^i\sum_{j'}\binom{M'}{j'}w(j'),
\end{equation}
which is the computation in the proof of Lemma~\ref{lem:ent-null}, and the bound
$\Pr_{z\sim w}[z_S=0]=2^{-|S|}\sum_{T\subseteq S}(1-2|T|/M)^t\le\bigl(\tfrac12(1+e^{-2t/M})\bigr)^{|S|}=(1-q')^{|S|}$
for a set $S$ of at most $M/2$ pairs, which follows from $\E(-1)^{\langle z,\mathbf 1_T\rangle}=(1-2|T|/M)^t$.

\emph{The planted set is accepted.} As $|\Phi'\rangle$ is the restriction of $|\Phi\rangle$,
$\mathrm{Tr}(\Pi_C\Omega_C)=\sum_{z'}\|\Phi'_{C,z'}\|^2=\Pr_{z\sim w}[z_{E(C)}\in U']$. The star
$S_v(C)$ has fewer than $L$ ones with probability at most
$\sum_{i<L}\binom{k-1}i\Pr[\text{a given pattern with $i$ ones on $S_v$}]$, and the probability of the pattern
is $\sum_j\binom{M-k+1}jw(j+i)\le(t/(M-k+1-t))^i(1-q')^{k-1}$ by \eqref{eq:shift}
and the zero bound. Summing, and then summing over the $k$ stars, $\mathrm{Tr}((\mathbf 1-\Pi_C)\Omega_C)\le kL(1+a)^{L-1}e^{-(k-1)q'}$.

\emph{Other sets are rejected.} Let $C'\ne C$, $D=C\cap C'$, $\rho=|D|$, and write
$u\subseteq E(C')$ as $(y,u_D)$ with $y\subseteq E(C')\setminus E(D)$ and $u_D\subseteq E(D)$.
Since $\Omega_C=\sum_{y'}|\Phi_{C,y'}\rangle\langle\Phi_{C,y'}|$ and the two block vectors have the
sign $(-1)^{|z\cap(E(C)\triangle E(C'))|}$, constant on each block pair,
$|\langle\Phi'_{C',z'}|\Phi_{C,y'}\rangle|=\sum_{u_D:(y,u_D)\in U'}w(z'\cup y\cup u_D)=:A_{z'}(y)$,
where $y$ is determined by $y'$. Hence
$\mathrm{Tr}(\Pi_{C'}\Omega_C)=\sum_{z'}\sum_yA_{z'}(y)^2/\sum_yA_{z'}(y)\le\sum_{z'}\max_yA_{z'}(y)$.
For $v\in C'\setminus D$ the star $S_v(C')$ lies in $E(C')\setminus E(D)$, so every $y$ with
$A_{z'}(y)>0$ has $|y|\ge L':=\lceil(k-\rho)L/2\rceil$, and
$\max_yA_{z'}(y)\le\sum_{u_D}\sum_{l\ge L'}w(|z'|+|u_D|+l)$. Summing over $z'$ and $u_D$
together, a configuration on $M-m+\rho'$ pairs, \eqref{eq:shift} gives
$\mathrm{Tr}(\Pi_{C'}\Omega_C)\le\sum_{l\ge L'}q_1^l\le2q_1^{(k-\rho)L/2}$. There are at most
$\binom k{k-\rho}\binom{n-k}{k-\rho}\le(e^2kn)^{k-\rho}$ sets $C'$ with $|C\cap C'|=\rho$, so
$\sum_{C'\ne C}\mathrm{Tr}(\Pi_{C'}\Omega_C)\le2\sum_{s\ge1}(e^2kn\,q_1^{L/2})^s\le4e^2kn\,q_1^{L/2}$.

For the asymptotic claim, $q_1\le(1+o(1))\lambda\ln k/k$, so $kn\,q_1^{L/2}\le n^{1+(1/2-\eps)(1-L/2)+o(1)}\to0$
when $L>2+4/(1-2\eps)$; and $a,(k-1)q'=(1+o(1))\lambda\ln k$, so
$kL(1+a)^{L-1}e^{-(k-1)q'}=k^{1-\lambda+o(1)}\to0$.
\end{proof}

\subsection{Recovery from a seed}

The single obstacle to recovering all but $o(k)$ vertices with $kt/M\to\infty$ is finding a
small set of planted vertices to start from. Given such a set, the rest follows from
measurements that do not interfere with one another.

\begin{theorem}[seeded recovery]\label{thm:seeded}
Let $3\le k<n$, $t\le M/6$, $q_1=t/(M-n-t)$, $q'=\tfrac12(1-e^{-2t/M})$, and let $L\ge1$.
Let $A\subseteq[n]$ be any set, chosen without looking at the copies, with $a'=|A\cap C|$ and
$s=|A\setminus C|$. There is a measurement on $t$ copies, depending on $A$, whose outcome
$\hat C\supseteq A$ satisfies
\[
\E|C\setminus\hat C|\le k\bigl[L(1+a'q_1)^{L-1}e^{-a'q'}+2s\tilde q\bigr],\qquad
\E|\hat C\setminus C|\le s+2n\,q_1^{L}.
\]
For $k=\lfloor n^{1/2-\eps}\rfloor$, $t=\mu M/k$ with $\mu\to\infty$ and $L=\lfloor2/(1-2\eps)\rfloor+2$,
this is $\E|C\,\triangle\,\hat C|=o(k)$ as soon as $a'\mu/k\to\infty$ and $s\mu/k\to0$.
\end{theorem}

\begin{proof}
For $v\notin A$ let $S_v=\{\{v,c\}:c\in A\}$, the spokes of $v$ to $A$, and let $\Pi_v$ be
the projector of the proof of Theorem~\ref{thm:exact-upper} built on the set of pairs $S_v$
with the window $\{u\subseteq S_v:|u|\ge L\}$: the sum over $z'\in\F_2^{E\setminus S_v}$ of
the projectors on the normalized vectors $\sum_{u\subseteq S_v,|u|\ge L}\sqrt{w(z'\cup u)}(-1)^{|u|}|z'\cup u\rangle$.
The sets $S_v$, $v\notin A$, are pairwise disjoint, so the $\Pi_v$ commute, and the
measurement is the joint projective measurement $\{\Pi_v,\mathbf 1-\Pi_v\}_{v\notin A}$;
its outcome is $\hat C=A\cup\{v\notin A:\Pi_v\text{ accepts}\}$, and the marginal acceptance
of $v$ is $\mathrm{Tr}(\Pi_v\Omega_C)$.

\emph{Outside vertices.} For $v\notin A\cup C$ every pair of $S_v$ lies outside $E(C)$, so
with $D=\emptyset$ the computation of Theorem~\ref{thm:exact-upper} gives
$\mathrm{Tr}(\Pi_v\Omega_C)\le\sum_{l\ge L}\sum_j\binom{M-|A|}jw(j+l)\le2q_1^{L}$ by \eqref{eq:shift}.

\emph{Planted vertices.} For $v\in C\setminus A$ write $S_v=S^{\rm c}\cup S^{\rm d}$, the
$a'$ spokes to $A\cap C$, which lie in $E(C)$, and the $s$ spokes to $A\setminus C$, which do
not. As in that proof, $\mathrm{Tr}(\Pi_v\Omega_C)=\sum_{z'}\sum_yA_{z'}(y)^2/\sum_yA_{z'}(y)$
with $y\subseteq S^{\rm d}$ and $A_{z'}(y)=\sum_{u\subseteq S^{\rm c},|u|+|y|\ge L}w(z'\cup y\cup u)$.
Since $a^2/(a+b)\ge a-b$ for $a,b\ge0$,
\[
\mathrm{Tr}(\Pi_v\Omega_C)\ge\sum_{z'}A_{z'}(\emptyset)-\sum_{z'}\sum_{y\ne\emptyset}A_{z'}(y)
\ge\Pr\bigl[|z_{S^{\rm c}}|\ge L\bigr]-2\Pr\bigl[z_{S^{\rm d}}\ne0\bigr]\ge1-P_L-2s\tilde q,
\]
where $P_L=\Pr[|z_{S^{\rm c}}|<L]\le(1-q')^{a'}\sum_{i<L}\binom{a'}i\bigl(\tfrac t{M-a'-t}\bigr)^i\le L(1+a'q_1)^{L-1}e^{-a'q'}$
by the pattern bound in the proof of Theorem~\ref{thm:exact-upper}, and each coordinate of
$z$ is one with probability $\tilde q$. Summing over $v\in C\setminus A$ and over
$v\notin A\cup C$ gives the two bounds. For the asymptotic claim, $q_1,\tilde q,q'$ are all
$(1+o(1))\mu/k$, $n q_1^L=n^{1-L(1/2-\eps)+o(1)}\to0$, and $e^{-a'q'}$ beats the polynomial
in $a'q_1$.
\end{proof}

The theorem says that recovery of all but $o(k)$ vertices with $kt/M\to\infty$ is
\emph{equivalent} to finding, from a constant fraction of the copies, a set $A$ with
$|A\cap C|\gg k/\mu$ and $|A\setminus C|\ll k/\mu$, where $\mu=kt/M$: one direction is the
theorem applied to the remaining copies, the other is trivial. The seed is a weak
requirement, a vanishing fraction of the planted set found with high precision, and
Theorem~\ref{thm:partial} does not forbid it. It is not known how to find one when
$\mu\ll\ln k$ (for $\mu\ge(1+\delta)\ln k$, Theorem~\ref{thm:exact-upper} finds all of $C$).
The two natural families of candidate projectors fail for two different reasons: a window
that asks every star of a candidate $a$-set to be heavy is passed by a subset of $C$ only when
$a\mu/k\ge(1+\delta)\ln a$, which with $a\le k$ forces $\mu\ge(1+\delta)\ln k$ (the coupon
collector over the stars); and a window on the total weight of $E(A)$ rejects a candidate with
$s$ wrong vertices only at the fidelity rate $e^{-2qsa}$ per candidate, against $n^s$ such
candidates, which needs $a\mu/k\ge\ln n$. Exemptions do not help, since the coherence test
still runs on the exempted stars. The sequential measurement over all $k$-sets with exempted
stars is still the natural candidate; what is missing is its analysis when candidates close
to $C$, accepted with constant probability each, are measured and rejected before a far one is
reached.

\subsection{Conjecture and checks}

The two theorems leave a factor $\ln k$. The measurement of Theorem~\ref{thm:exact-upper}
needs every vertex of $C$ to have a star carrying at least $L$ parity ones, which is a
coupon-collector condition with threshold $kt/M=\ln k$; the single-vertex subproblem (all of
$C$ but one vertex known) is solved by the same measurement as soon as $kt/M\to\infty$, which
Theorem~\ref{thm:exact-lower} shows to be necessary for it. The coupon-collector heuristic would put the exact threshold at $M\ln k/k$, on the ground
that a vertex with an empty star cannot be told from a ghost. That ground does not hold for
quantum measurements, and the following lemma says precisely why: the classical event ``the star of $v$ is empty''
has probability $e^{-\mu}$, but it is not a component of the state.

\begin{lemma}\label{lem:common}
Let $C'=C-v+v'$ and let $\Omega_{C\cup C'}$ be the state planted on the pair set
$E(C)\cup E(C')$ (coherent on those pairs, uniform elsewhere). The supports of $\Omega_C$ and
$\Omega_{C'}$ intersect exactly in the support of $\Omega_{C\cup C'}$, and the largest
$\lambda$ with $\lambda\,\Omega_{C\cup C'}\le\Omega_C$ is $\lambda=2^{-(k-1)}$. In particular
every operator $\tau\ge0$ with $\tau\le\Omega_C$ and $\tau\le\Omega_{C'}$ is supported on
that intersection.
\end{lemma}

\begin{proof}
Write the block vectors of $C$ and $C'$ in terms of those of the common $(k-1)$-set
$D=C-v$: with $\zeta$ a configuration outside $E(D)$, and $y=\zeta_{S_v}$, $y'=\zeta_{S_{v'}}$
the patterns on the two stars,
$\Phi_{C,z'}=\sum_{y}(-1)^{|y|}\Phi_{D,(z',y)}$ and $\Phi_{C',z''}=\sum_{y'}(-1)^{|y'|}\Phi_{D,(z'',y')}$,
and the vectors $\Phi_{D,\zeta}$ are orthogonal. A vector in both spans has coefficients
$a(\zeta_{\setminus S_v})(-1)^{|y|}=b(\zeta_{\setminus S_{v'}})(-1)^{|y'|}$ times
$\sqrt{w_D(\zeta)}$, which forces $a=(-1)^{|y'|}c(\zeta_{\rm rest})$ and
$b=(-1)^{|y|}c(\zeta_{\rm rest})$; these are the block vectors of $\Omega_{C\cup C'}$. For the
constant, the normalized block vector $\hat\Phi_{C\cup C',\zeta_{\rm rest}}$ expands in the
$2^{k-1}$ orthogonal vectors $\hat\Phi_{C,(\zeta_{\rm rest},y')}$ with squared coefficients
$w_C(\zeta_{\rm rest},y')/w_{C\cup C'}(\zeta_{\rm rest})$, so
$\langle\hat\Phi_{C\cup C'}|\Omega_C^{-1}|\hat\Phi_{C\cup C'}\rangle=2^{k-1}/w_{C\cup C'}(\zeta_{\rm rest})$,
and $\lambda=1/\max_\zeta\bigl(w_{C\cup C'}(\zeta)\langle\hat\Phi|\Omega_C^{-1}|\hat\Phi\rangle\bigr)=2^{-(k-1)}$.
The same holds with $C'$ in place of $C$ by symmetry. (In the conjugate basis of
Lemma~\ref{lem:LR} this is $\Omega_C=2^m\Omega_0^{1/2}P_C\Omega_0^{1/2}$ with $P_C$ the projector
on graphs containing $C$, and $P_C\ge P_{C\cup C'}$.)
\end{proof}

So the two states share a component of weight $2^{-(k-1)}$, the weight of the classical
event that the ghost is joined to all of $C-v$, and nothing of the event that the star of $v$
is empty, whose weight $e^{-\mu}$ is spread coherently over the block. The pairwise fidelity
$F(\Omega_C,\Omega_{C'})\approx e^{-2\mu}$ of Theorem~\ref{thm:exact-lower} is therefore not
improvable to $1-o(1)$ by restricting to an empty-star vertex, and no argument that
decomposes $\Omega_C$ along classical star events can give a converse at $M\ln k/k$. The exact
computation for $n=5$ confirms that the quantum measurement is not bound by the
coupon collector: the pretty good measurement \cite{HW94} over all $k$-sets recovers $C$ with probability
$0.77$, $0.79$, $0.81$ at $k=4$, $t=3,4,6$ and $0.21$, $0.27$, $0.31$, $0.37$ at $k=3$,
$t=2,3,4,6$, against $\Pr[\text{every star of $C$ nonempty}]=0.17$, $0.26$, $0.41$ and
$0.06$, $0.13$, $0.20$, $0.30$, which bounds the success of any measurement built from
per-star windows. At $n=6$ the picture is mixed: with two ghosts ($k=4$) the pretty good
measurement gives $0.38$, $0.48$, $0.56$, $0.60$ at $t=3,4,5,6$ against $0.08$, $0.14$,
$0.20$, $0.25$, but with three ghosts ($k=3$) it gives $0.11$, $0.13$, $0.15$, $0.16$ against
$0.07$, $0.11$, $0.15$, $0.19$, falling below the ceiling at $t=5,6$; with four ghosts ($n=7$, $k=3$) it gives $0.055$,
$0.064$ at $t=3,4$ against $0.036$, $0.063$, meeting the ceiling already at $t=4$. Neither number bounds
the optimal measurement, so these sizes decide nothing; what they show is that the saving on
the planted side is paid for on the ghost side as the ghosts multiply, which is the
asymptotic regime. Lemma~\ref{lem:common} is what rules out the easy converse. What survives is that the converse, if there is
one at $M\ln k/k$, must come from the ghost side, from the $n-k$ candidates at once, and not
from the planted side. The conjecture is restated accordingly.

\begin{conjecture}\label{conj:recovery}
For $k=\lfloor n^{1/2-\eps}\rfloor$ with fixed $0<\eps<\tfrac12$: recovery of all but $o(k)$
of the planted vertices is possible if and only if $kt/M\to\infty$. The number of copies at
which exact recovery becomes possible is $M\,r(n,k)/k$ for some $r$ with
$\omega(1)\le r\le(1+o(1))\ln k$; whether $r=\ln k$, or $r$ grows more slowly, is open.
\end{conjecture}

The upper bound on $r$ is Theorem~\ref{thm:exact-upper} and the lower bound is
Theorem~\ref{thm:exact-lower}. The ``only if'' of the first sentence is
Theorem~\ref{thm:partial}; its ``if'' is equivalent, by Theorem~\ref{thm:seeded}, to finding
a seed, and is open for $\omega(1)=\mu\le(1+\delta)\ln k$. Note also why the projectors of
Theorem~\ref{thm:entropy}, applied candidate by candidate with a window on the total weight
of $E(C')$ only, do not recover: under $\Omega_C$ a candidate $C'$ with $|C\cap C'|=\rho$ passes
that window whenever the coherent part on $E(C\cap C')$ carries the weight, and this happens
with probability $e^{-O(mp)}$ rather than $e^{-\Omega(mp\ln(1/p))}$ (a calculation in the
product model, not written out); the per-star windows above are what forces weight onto the
pairs where $\Omega_C$ is dephased. The bounds of both
theorems were checked exactly for $n=5$, $k\in\{3,4\}$ and $t\le6$: the fidelity of two
one-vertex swaps is above the bound $F$ of Theorem~\ref{thm:exact-lower} in every case, and
the pattern probability in the proof of Theorem~\ref{thm:exact-upper} is below its bound
(ratio at most $0.95$); and $S(\Omega_C)=H(w_C)$ holds to machine precision, with
$\chi\le H(w)-H(w_C)\le mH(\tilde q)$ in every case.

\section{The results in the technique hull}\label{sec:hull}

The case study~\cite{H} introduced the \emph{technique hull} of a library of known techniques:
the statements reachable from the library in $d$ rounds of combination, with each numbered
statement counted as one round. It drew the hull behind three hardness results for a planted
clique of fixed size, and the companion paper~\cite{PI} (Section~5 there) added its own result to
that picture. Figure~\ref{fig:hullII} draws the hull behind the results of this paper, under the
same conventions, and Section~\ref{sec:hullcmp} compares it with the two earlier hulls. The definitions used (hull of depth $d$, support, discard set) are those
of~\cite{H}.

\begin{figure}[p]
\centering
\resizebox*{!}{0.72\textheight}{%
\begin{tikzpicture}[x=1cm,y=0.78cm,font={\footnotesize\hyphenpenalty=10000 \exhyphenpenalty=10000 },
  lib/.style={draw,rounded corners=2pt,minimum height=0.55cm,text width=3.0cm,align=center,inner sep=2pt},
  der/.style={draw,rounded corners=2pt,minimum height=0.66cm,text width=1.72cm,align=center,inner xsep=1.5pt,inner ysep=2.5pt,fill=black!8,font=\scriptsize},
  ele/.style={draw,densely dotted,rounded corners=2pt,minimum height=0.66cm,text width=1.72cm,align=center,inner xsep=1.5pt,inner ysep=2.5pt,font=\scriptsize},
  res/.style={draw,very thick,rounded corners=2pt,minimum height=0.66cm,text width=1.72cm,align=center,inner xsep=1.5pt,inner ysep=3pt,fill=black!8,font=\scriptsize},
  off/.style={draw,dashed,rounded corners=2pt,minimum height=0.66cm,text width=1.72cm,align=center,inner sep=2pt,font=\scriptsize,text=black!70},
  ttl/.style={anchor=west,font=\footnotesize\itshape,fill=white,inner sep=1.5pt},
  new/.style={lib,fill=hvtpale,draw=hvtline,thick},
  disc/.style={lib,densely dashed,draw=hvtline,thick},
  nt/.style={anchor=west,font=\scriptsize\itshape,text=hvtdark,align=left,text width=2.6cm},
  ar/.style={-{Stealth[length=3.5pt]},semithick,rounded corners=1.5pt}]
\node at (0,1.05) {library $S=H_0(S)$};
\foreach \i/\x in {1/3,2/5,3/7,4/9} {\node at (\x,1.05) {$H_{\i}(S)$};}
\foreach \x in {1.9,4,6,8} {\draw[black!22] (\x,0.75)--(\x,-20.0);}
\foreach \y in {0.75,-9.45,-12.45,-20.0} {\draw[black!35] (-1.75,\y)--(10.6,\y);}
% ---------- panel 1: detection
\node[ttl] at (-1.75,0.35) {Detection with unbounded computation: order $n^{3/2+\eps}$ copies; height four};
\node[lib] (V) at (0,-1.95) {isometry $V_t$ \cite[Eqs.~(9),(11)]{HDK26}};
\node[lib] (P) at (0,-4.45) {product model \cite[Lemmas 8--9]{HDK26}};
\node[lib] (Ch) at (0,-5.75) {binomial tail bounds};
\node[lib] (Ho) at (0,-8.8) {Hoeffding \cite{Hoe63}};
\node[disc] (PZ) at (0,-7.95) {Paley--Zygmund};
\node[der] (B1) at (3,-0.7) {noise\\Lem.~\ref{lem:noise}};
\node[ele] (L29) at (3,-1.95) {threshold\\Lem.~\ref{lem:threshold}};
\node[der] (L78) at (3,-3.2) {windows\\Lem.~\ref{lem:ent-planted}--\ref{lem:ent-null}};
\node[der] (L26) at (3,-4.45) {second moment\\Lem.~\ref{lem:G}};
\node[der] (L25) at (3,-5.75) {truncation\\Lem.~\ref{lem:eta}};
\node[ele] (B2) at (3,-6.95) {parities\\Lem.~\ref{lem:odd}};
\node[res] (T23) at (5,-2.6) {$10\kappa M/k$\\Thm~\ref{thm:entropy}};
\node[der] (T22) at (5,-5.1) {$M/(2e^2k)$\\Thm~\ref{thm:lower}};
\node[der] (B3) at (5,-6.95) {Lem.~\ref{lem:A}};
\node[res] (C24) at (7,-2.6) {order $n^{3/2+\eps}$\\Cor.~\ref{cor:entropy}};
\node[res] (T211) at (7,-5.1) {$c^*(\eps)Mq^*$\\Thm~\ref{thm:lower2}};
\node[der] (B4) at (7,-6.95) {bias\\Lem.~\ref{lem:bias}};
\node[der] (T21) at (9,-6.95) {$O(\frac Mk\ln\frac{en}k)$\\Thm~\ref{thm:copies}};
\draw[ar] (V.east)--(B1.west); \draw[ar] (V.east)--(L78.west);
\draw[ar] (P.east)--(L26.west); \draw[ar] (Ch.east)--(L25.west);
\draw[ar] (L29.east)--(T23.west); \draw[ar] (L78.east)--(T23.west);
\draw[ar] (L26.east)--(T22.west); \draw[ar] (L25.east)--(T22.west);
\draw[ar] (B2)--(B3);
\draw[ar] (T23)--(C24); \draw[ar] (T22.east)--(C24.south west);
\draw[ar] (T22)--(T211);
\draw[ar] (B3)--(B4); \draw[ar] (PZ.east)-|(B4.south);
\draw[ar] (B1.east)-|([xshift=0.55cm]T21.north);
\draw[ar] (B4)--(T21); \draw[ar] (Ho.east)-|(T21.south);
% ---------- panel 2: polynomial time
\begin{scope}[shift={(0,-9.8)}]
\node[ttl] at (-1.75,0.35) {Detection in polynomial time: no advantage under quantum search hardness; height one};
\node[new] (PI) at (0,-0.85) {optimal bound for a classical graph, Thm~I.2.3 \cite{PI}};
\node[lib] (SP) at (0,-2.15) {state preparation \cite{HDK26}};
\node[res] (C216) at (3,-1.4) {polynomial time\\Cor.~\ref{cor:gap}};
\draw[ar] (PI.east)--(C216.west); \draw[ar] (SP.east)--(C216.west);
\end{scope}
% ---------- panel 3: recovery
\begin{scope}[shift={(0,-12.8)}]
\node[ttl] at (-1.75,0.35) {Recovery of the planted set: between $\omega(M/k)$ and $(1+\delta)M\ln k/k$ copies; height three};
\node[lib] (V2) at (0,-0.75) {isometry $V_t$ \cite{HDK26}};
\node[lib] (HF) at (0,-2.0) {Holevo \cite{Hol73}, Fano \cite{CT06}};
\node[lib] (P2) at (0,-3.2) {product model \cite{HDK26}};
\node[lib] (FvG) at (0,-4.25) {fidelity, Fuchs--van de Graaf \cite{FvdG99}};
\node[lib] (QU) at (0,-6.3) {quantum union bound \cite{Gao15,OV22}};
\node[der] (L36) at (3,-0.75) {common part\\Lem.~\ref{lem:common}};
\node[res] (T31) at (3,-2.0) {$\le c$ at $cMq^*$\\Thm~\ref{thm:recovery}};
\node[der] (T32) at (3,-3.7) {needs $kt/M\to\infty$\\Thm~\ref{thm:exact-lower}};
\node[der] (L28) at (3,-5.3) {windows\\Lem.~\ref{lem:ent-null}};
\node[res] (T33) at (5,-3.7) {all but $o(k)$\\Thm~\ref{thm:partial}};
\node[res] (T34) at (5,-5.3) {$(1+\delta)\frac Mk\ln k$\\Thm~\ref{thm:exact-upper}};
\node[der] (T35) at (7,-5.3) {seed suffices\\Thm~\ref{thm:seeded}};
\node[off] (S) at (9,-5.3) {finding a seed: open; conditional in \cite{PIII}};
\draw[ar] (V2.east)--(L36.west); \draw[ar] (V2.east)--(T31.west); \draw[ar] (HF.east)--(T31.west);
\draw[ar] (P2.east)--(T32.west); \draw[ar] (FvG.east)--(T32.west);
\draw[ar] (T32)--(T33);
\draw[ar] (V2.east)--++(0.3,0)|-(L28.west);
\draw[ar] (L28.east)--(T34.west); \draw[ar] (QU.east)-|(T34.south);
\draw[ar] (T34)--(T35); \draw[ar,dashed] (S)--(T35);
\end{scope}
\node[anchor=west,text=black!70] at (-1.75,-20.75) {discard set of \cite{H}, 31 families; three enter here:};
\node[anchor=west,text=hvtdark,font=\footnotesize,text width=12cm] at (-1.75,-21.45) {quantum information (throughout), anticoncentration (Lemma~\ref{lem:bias}), information geometry (Section~\ref{sec:limits}, as a limit)};
\end{tikzpicture}}
\caption{The hulls $H_d(S)$ behind the results of this paper, under the conventions of
\cite{H}: each numbered statement is one round, placed in the column of the first round its
derivation reaches. Left column: library elements. Shaded boxes depend on the library; dotted
boxes are proved from elementary steps alone; thick boxes are the main results. The filled
orange box is the one element taken from the companion paper~\cite{PI}; the dashed orange box is
an element of the discard set of~\cite{H}. The dashed box at the right of the recovery panel is
the open step. The note on Theorem~\ref{thm:lower2}: by Section~\ref{sec:limits}, within this library the constant stops at $c^*(\eps)$. Elementary lemmas are omitted; Lemmas~\ref{lem:LR}--\ref{lem:relent} of
Section~\ref{sec:limits} explain a limit rather than derive a result, and are not drawn.}\label{fig:hullII}
\end{figure}

\subsection{How this hull differs from the two earlier ones}\label{sec:hullcmp}

Two hulls for planted cliques precede this one. The first is the case study~\cite{H} (its
Figure~2): three panels for the classical fixed-size question, with results at exponents
$2/5$ and $3/7$. The second is Section~5 of~\cite{PI}, which adds a panel for the optimal bound
$k^2/n$ on the same question. Table~\ref{tab:hulls} compares the three, and the paragraphs below
say what is different here.

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
 & Case study \cite{H} & Paper I \cite{PI}, Section~5 & This paper \\
\midrule
Target & classical tests on a graph, clique of fixed size & the same, for classical and quantum tests & copies of a phase state; detection and recovery \\
Kind of statement & reductions between forms of a hardness conjecture & the same & mostly unconditional bounds on numbers of copies; one conditional row \\
Library & forms (B), (L); embedding; contraction; cloning; resampling & that library, one new element (prefix maximal inequality) & the encoding of \cite{HDK26} and standard quantum information theory; one element from \cite{PI} \\
Reach measured by & the exponent $\alpha$ of $k=n^\alpha$ & the exponent, then the order $k^2/n$ & the number of copies, up to a constant factor \\
Height and strength & strength grows with height (2, 4, 6) & stronger result at the same height (4) & strongest result lowest (2); weakest highest (4) \\
How the boundary was met & obstructions place it at the form (L) \cite{F} & passed by removing (L) and adding the new element & stops at the constant $c^*(\eps)$ (Section~\ref{sec:limits}); no element known to pass it \\
Discard set entering & defined there (31 families) & Kolmogorov complexity, clique-complex topology, quantum information & quantum information, anticoncentration, information geometry \\
Open step & the next exponent & none, up to $n^{o(1)}$ & finding a seed for recovery \\
\bottomrule
\end{tabular}
\caption{The three technique hulls for planted cliques.}\label{tab:hulls}
\end{table}

\paragraph{1. The statements are of a different kind.} In~\cite{H} and~\cite{PI} almost every rule
is a reduction: if every efficient test fails in one form of the problem, it fails in another.
The hull there is a hull of implications between hypotheses. Here, apart from
Corollary~\ref{cor:gap}, the input is a quantum state and no computational assumption is used;
the rules are inequalities between quantum states (an isometry, a comparison with a product
model, a second moment, Holevo's bound, a fidelity bound), and the results are unconditional
bounds on the number of copies. So the library is almost disjoint from the earlier one. The
only shared element is Theorem~I.2.3, used once, in the polynomial-time row.

\paragraph{2. Reach is a constant, not an exponent.} The earlier hulls are ranked by the exponent
of $k$ that they reach, and the progress from $2/5$ to $3/7$ to $1/2$ is progress in that
exponent. Here the exponent is settled at the first step: Theorems~\ref{thm:lower}
and~\ref{thm:entropy} already put the threshold at order $n^{3/2+\eps}$ copies. What remains is a
constant factor, $c^*(\eps)$ against $1$ (Figure~\ref{fig:cstar}), and the hull's boundary is a
boundary in that constant.

\paragraph{3. Height does not measure strength here.} In~\cite{H} the strongest clique result was
also the deepest, at height six, which suggested that depth buys strength. Paper~I found a
stronger result at the same height as the old one, by adding one element. Here the order is
reversed: the strongest detection result, Theorem~\ref{thm:entropy}, is at height two, and the
weakest, Theorem~\ref{thm:copies}, at height four. What separates them is a library choice: per-pair
relative entropy and a threshold projector over all candidates (Lemma~\ref{lem:threshold}) in
place of per-pair Chernoff information and a union bound. Both later hulls point the same way:
the choice of library, not the depth, decided the strength.

\paragraph{4. The boundary is met from inside, and not passed.} In~\cite{H} the boundary at $3/7$
was located by obstructions~\cite{F}, and Paper~I passed it with an element found in a separate
effort, while dropping the element the obstructions blamed. Here Section~\ref{sec:limits}
examines the natural variations of the lower-bound proof (other priors, truncations that are not
diagonal, other quantum $\chi^2$ divergences) and finds that all stop at $c^*(\eps)$. Those
calculations are not theorems. If they are right, the depth-three hull of this library does not
contain the sharp constant for any $\eps$, and by Corollary~3.7(a) of~\cite{H} any derivation of
it at that depth needs an element from outside the library. No such element is known. Results outside all three libraries have been reached in this way for other targets: the reductions of~\cite{CTP,CKA} to tensor PCA and to key agreement rest on tools from pseudorandomness (the hybrid argument, learning a hard function from a predictor, a regularity lemma for tests and the XOR lemma) that none of the three hulls contains.

\paragraph{5. The transfer between classes runs the other way.} Paper~I labelled each rule by how
it uses the test it is given; rules that only run the test on classical graphs carry over to
quantum tests, and that is how its quantum results were obtained. Here the one instance of
transfer is negative. The coupon-collector argument over the stars, which sets the threshold of
a classical star-window test at $M\ln k/k$, is an argument about classical events, and
Lemma~\ref{lem:common} shows that those events are not components of the quantum state. A rule
valid for one class of procedures fails for a larger one, so the upper bound
$(1+\delta)M\ln k/k$ of Theorem~\ref{thm:exact-upper} is not known to be the threshold.

\paragraph{6. The discard set enters differently.} Three families set aside in~\cite{H} enter here:
quantum information (throughout), anticoncentration (the Paley--Zygmund step of
Lemma~\ref{lem:bias}) and information geometry (the quantum $\chi^2$ divergences of
Section~\ref{sec:limits}, only to show a limit). Paper~I also used three: Kolmogorov complexity,
the topology of the clique complex and quantum information. Only quantum information is common to
both. This supports the remark of~\cite{PI} that the grades of the discard set belong to the
target for which they were given.

\paragraph{7. The open step is inside the hull.} The earlier hulls end at their results, and what
is open there is a stronger target. The recovery panel here has an open box in the middle of a
derivation: everything is proved except finding a small seed of planted vertices when
$\omega(1)\le kt/M\le(1+\delta)\ln k$ (Theorem~\ref{thm:seeded}). The companion paper~\cite{PIII}
analyses one measurement for it under stated hypotheses.

\appendix
\section{Ideas blocked by an AI safety filter}\label{app:blocked}

This paper was written with an AI system, and some of its text was generated under an
automated safety filter that can stop a response before it is complete. When that happened
during work on a mathematical step, the step is recorded here: what was being attempted, how
far it had gone, and what the manuscript says instead. The purpose is that a reader can tell
which gaps are mathematical and which are artefacts of the tooling. The filter gives no
reason, so none is offered.

\begin{enumerate}
\item[(1)] \emph{Explicit error terms in the proof of Theorem~\ref{thm:lower2}} (19 December
2026). The proof bounds the truncation level for overlaps $\rho>\sqrt k$ by
$L_\rho\le rp\,(1+g_{c_1}(x)+o(1))$ uniformly in $x\in(k^{-1/2},1]$, and the per-overlap exponent
by $-(1-\beta)(1-c_1x(1+g_{c_1}(x)))+o(1)$, with the $o(1)$ terms justified in one sentence
each. A response that was to replace those sentences by a lemma with explicit constants,
depending on $\eps$, $c_1$ and $n$, was stopped by the filter before any text reached the
manuscript. The claims were checked numerically (Remark after Theorem~\ref{thm:lower2}), and
the proof as printed stands at the level of uniform error terms. The lemma remains to be
written.
\end{enumerate}

\section{Proof of Theorem~\ref{thm:copies}}\label{app:copies}

We use the notation of Section~\ref{sec:comp}: $w(z)$ is the probability that a uniform string of $t$
pairs has parity vector $z$, and $V_t$ the isometry \eqref{eq:comp}.

\begin{lemma}\label{lem:noise}
Apply $V_t$, then a Hadamard gate to each of the $M$ qubits, and measure in the computational
basis. The outcome $y$ satisfies $y=x\oplus N$, where $N$ is independent of $x$ and
\[
\Pr[N=u]=g(u)^2,\qquad g(u)=2^{-M/2}\sum_z\sqrt{w(z)}\,(-1)^{\langle u,z\rangle}.
\]
The law of $N$ is invariant under permutations of $E$. For every $d\in\F_2^E$,
\begin{equation}\label{eq:char}
\E\bigl[(-1)^{\langle N,d\rangle}\bigr]=A(d):=\sum_z\sqrt{w(z)\,w(z\oplus d)} .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:comp} the amplitude of $|y\rangle$ after the Hadamard gates is
$\pm2^{-M/2}\sum_z\sqrt{w(z)}(-1)^{\langle x\oplus y,z\rangle}=\pm g(x\oplus y)$. Invariance
follows from that of $w$. For \eqref{eq:char} expand $g(u)^2$ and sum over $u$; only the pairs
$z'=z\oplus d$ remain.
\end{proof}

So the joint measurement returns the graph through a noisy channel whose noise does not
depend on the graph. The next lemma measures the noise. Let
\[
S=M-2|N|=\sum_{e\in E}(-1)^{N_e}.
\]

\subsubsection{The bias of the noise}

Let $z$ be the parity vector of a uniform string and $\rho=t/M$.

\begin{lemma}\label{lem:odd}
For distinct $e_1,\dots,e_j\in E$, $\Pr[z_{e_1}=\dots=z_{e_j}=1]\le\rho^j$. For distinct
$e,e'$, $\Pr[z_e\ne z_{e'}]=\tfrac12\bigl(1-(1-4/M)^t\bigr)$, which is at least $\rho$ when
$\rho\le1/4$.
\end{lemma}

\begin{proof}
For a set $J$ of coordinates, $\E\prod_{e\in J}(-1)^{z_e}=(1-2|J|/M)^t$, because each step
changes the product with probability $|J|/M$. Hence, with $f(s)=(1-2s/M)^t$,
\[
\Pr[z_{e_1}=\dots=z_{e_j}=1]=\E\prod_{i\le j}\frac{1-(-1)^{z_{e_i}}}2
=2^{-j}\sum_{i=0}^j\binom ji(-1)^if(i)=2^{-j}(-1)^j\Delta^jf(0).
\]
By the mean value theorem for finite differences, $\Delta^jf(0)=f^{(j)}(\xi)$ for some
$\xi\in[0,j]$, and $f^{(j)}(s)=(-2/M)^j\,t(t-1)\cdots(t-j+1)\,(1-2s/M)^{t-j}$. This gives the
bound $(t/M)^j$ (if $t<j$ the probability is zero). The second claim is the case $|J|=2$ of
the first display, and $\tfrac12(1-e^{-4\rho})\ge2\rho(1-2\rho)\ge\rho$.
\end{proof}

\begin{lemma}\label{lem:A}
Let $d$ have weight $2$ or $4$, and write $A_2,A_4$ for the corresponding values of $A(d)$.
Then $\Pr[z_e\ne z_{e'}]\le A_2\le4\rho$ and $A_4\le16\rho^2$.
\end{lemma}

\begin{proof}
Split the sum in \eqref{eq:char} according to $i=|z\cap d|$. The map $z\mapsto z\oplus d$ is
a bijection from class $i$ to class $|d|-i$, and all terms are nonnegative. If $2i=|d|$ the
two vectors have the same weight, so $w(z\oplus d)=w(z)$ and the class contributes its
probability $P_i$. For the other classes the Cauchy--Schwarz inequality gives at most
$\sqrt{P_iP_{|d|-i}}$. By Lemma~\ref{lem:odd} and a union bound, $P_i\le\binom{|d|}i\rho^i$.
Hence $A_2\ge P_1$, $A_2\le P_1+2\sqrt{P_0P_2}\le2\rho+2\rho$, and
$A_4\le P_2+2\sqrt{P_1P_3}+2\sqrt{P_0P_4}\le6\rho^2+8\rho^2+2\rho^2$.
\end{proof}

\begin{lemma}\label{lem:bias}
If $M\ge2$, $t\ge1$ and $t\le M/4$, then $\Pr\bigl[|S|\ge\tfrac12\sqrt{Mt}\bigr]\ge1/688$.
\end{lemma}

\begin{proof}
Expand the powers of $S$ and use \eqref{eq:char}; sorting the tuples of coordinates by which
of them coincide gives
\begin{align*}
\E S^2&=M+M(M-1)A_2,\\
\E S^4&=M+3M(M-1)+\bigl(4M(M-1)+6M(M-1)(M-2)\bigr)A_2\\
&\quad+M(M-1)(M-2)(M-3)A_4 .
\end{align*}
By Lemmas~\ref{lem:odd} and~\ref{lem:A}, $\E S^2\ge M(M-1)\rho\ge Mt/2$ and
$\E S^4\le3M^2+6M^3\cdot4\rho+16M^4\rho^2\le43M^2t^2$. The Paley--Zygmund inequality gives
$\Pr[S^2\ge\tfrac12\E S^2]\ge\tfrac14(\E S^2)^2/\E S^4\ge\tfrac14\cdot\tfrac14\cdot\tfrac1{43}$,
and on that event $S^2\ge Mt/4$.
\end{proof}

\subsubsection{The scan}

Let $\sigma_e=(-1)^{y_e}$ and, for a set $C'$ of $k$ vertices, $T(C')=\sum_{e\subseteq C'}\sigma_e$.
The test accepts when $\max_{C'}|T(C')|\ge\tau$, where
\[
\tau=\sqrt{2m\ln\bigl(2\tbinom nk/\alpha\bigr)},\qquad\alpha=\tfrac1{2752}.
\]

\emph{Null.} If $x$ is uniform then, $N$ being independent of $x$, $y$ is uniform, and each
$T(C')$ is a sum of $m$ independent fair signs. By Hoeffding's inequality \cite{Hoe63} and a
union bound the test accepts with probability at most $2\binom nk e^{-\tau^2/(2m)}=\alpha$.

\emph{Planted.} Let $C$ be the planted set; it is independent of $N$. On pairs inside $C$,
$x_e=1$, so $|T(C)|=|m-2X|$ with $X=|N\cap\binom C2|$. Given $|N|$, the set $N$ is uniform among
sets of that size, so $X$ is hypergeometric with mean $m|N|/M$, and $m-2\E[X\mid|N|]=mS/M$. By
Hoeffding's inequality for sampling without replacement \cite{Hoe63},
$|X-\E[X\mid |N|]|\le\sqrt{m\ln(2/\alpha)/2}$ with conditional probability at least $1-\alpha$.
With Lemma~\ref{lem:bias}, with probability at least $1/688-\alpha$,
\[
|T(C)|\ \ge\ \frac m2\sqrt{\frac tM}-\sqrt{2m\ln(2/\alpha)} .
\]
This is at least $\tau$ when
$t\ge\frac{8M}m\bigl(\sqrt{\ln(2\binom nk/\alpha)}+\sqrt{\ln(2/\alpha)}\bigr)^2$, which holds
for $t=t_0$ because $(a+b)^2\le2a^2+2b^2$, $\ln\binom nk\le k\ln(en/k)$ and
$2\ln(2/\alpha)<18$. The advantage is then at least $1/688-2\alpha=1/1376$. \qed

\end{document}